\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,top=2.5cm,bottom=2.5cm,left=2.6cm,right=2.6cm]{geometry}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,tabularx,longtable}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=blue!45!black,
  urlcolor=blue!55!black,
  bookmarks=true,
  bookmarksnumbered=true,
  unicode=true
]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{openproblem}[theorem]{Open Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\HH}{\mathbb H}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Arg}{\operatorname{Arg}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\cond}{\operatorname{cond}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\RE}{\operatorname{Re}}
\newcommand{\IM}{\operatorname{Im}}
\newcommand{\Shaf}{\mathrm{Sha}}

\newcommand{\Fil}{\operatorname{Fil}}
\newcommand{\fib}{\operatorname{fib}}
\newcommand{\GL}{\operatorname{GL}}
\DeclarePairedDelimiter{\abs}{|}{|}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}

\title[Local constants, signed determinants, and phases]{Local constants, signed determinants, and phases of Artin twists}
\author{Zeng Chunping}
\address{}
\email{}
\date{January 2, 2027}

\hypersetup{
  pdftitle={Local constants, signed determinants, and phases of Artin twists},
  pdfauthor={Zeng Chunping},
  pdfsubject={Arithmetic of elliptic curves and twisted L-functions},
  pdfkeywords={elliptic curves, Artin twists, local constants, leading-coefficient phases, modular symbols, signed determinants}
}
\setlist[enumerate]{itemsep=0.35em,topsep=0.45em}
\setlist[itemize]{itemsep=0.25em,topsep=0.4em}
\begin{document}

\begin{abstract}
This paper studies root numbers and the residual binary signs of leading coefficients of Dirichlet twists of modular elliptic curves. A normalized degree-one Tate integral gives closed local-constant formulas, and the Hecke--Miyake functional equation gives the Gauss-sum root number and a two-ray description of every nonzero leading coefficient.

A two-parameter approximate functional equation eliminates both the central value and the root number. Its derivative-kernel form computes every Taylor coefficient of the completed $L$-function with explicit truncation bounds; a recurrence then recovers the Taylor coefficients of the uncompleted $L$-function. Once the vanishing order is known or independently certified, rigorous interval arithmetic certifies the residual sign and modulus. Logarithmic modulus orbits under algebraic-unit scaling are compact tori. Although no continuous global section exists in positive dimension, shortest lattice representatives with lexicographic tie-breaking give a canonical discontinuous normalization section.

For a nonzero central value with rational modular-symbol period coordinates, finite Manin-symbol arithmetic and Gauss sums give an exact real algebraic $2\times2$ determinant. In the nondegenerate and period-parity cases, its sign is the
residual sign and the same determinant gives exact modulus formulas with one
positive period. Fourteen certified examples on $11\mathrm{a}1$ include seven
negative signs. Positive-semidefinite Hermitian height determinants cannot recover these negative branches. All completed Taylor coefficients are expressed by cuspidal moment periods. An effective exact arithmetic presentation of these moments, if available, gives a terminating algorithm for the vanishing order and its leading coefficient.

For $h^1(A)\otimes\tau$, a coefficient-space formula expresses the phase through a signed period--height value and a normalized algebraic coefficient. An oriented compact-cohomology candidate gives all individual leading coefficients precisely when an explicit calibration hypothesis holds. Finite-character interpolation reduces orientation comparison to rank-zero twists, while classical Mazur--Tate and Fitting-ideal theorems give integral tests in infinitely many tame cases. Under the signed-generator input, untwisted real evaluation needs no further calibration hypothesis; an isogeny condition gives multiquadratic signed gluing, including non-CM examples at two. A nonreal CM derivative of argument $\pi/16$ is proved independently. The remaining obstructions are reduced to non-potentially-abelian signed tensor calibration and effective exact presentation of higher cuspidal moments. No unconditional general Artin phase formula or refined equivariant BSD identity is asserted.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Background and problem}

Let $E/\QQ$ be an elliptic curve of conductor $N_E$, and let
\[
 f_E(z)=\sum_{n=1}^{\infty}a_n(E)e^{2\pi inz}
\]
be the weight-two newform attached to $E$ by modularity
\cite{Wiles1995,BCDT2001}. For a primitive Dirichlet character $\chi$, write
\[
 L(E,\chi,s)=\sum_{n=1}^{\infty}\frac{a_n(E)\chi(n)}{n^s}.
\]
When $\chi$ has odd prime conductor $q$ and $(q,N_E)=1$, the Hecke--Miyake
functional equation expresses the symmetry of this function about $s=1$.
If $m=\ord_{s=1}L(E,\chi,s)$, its leading Taylor coefficient is
\[
 z_\chi:=\frac{L^{(m)}(E,\chi,1)}{m!}
 =\lim_{s\to1}\frac{L(E,\chi,s)}{(s-1)^m}.
\]
The functional equation determines $z_\chi/\overline{z_\chi}$, but it does not
distinguish $z_\chi$ from $-z_\chi$. After choosing a canonical square root
$u_\chi$ of that reflection ratio, there remains exactly one sign
$\sigma_\chi\in\{\pm1\}$ such that
\[
 z_\chi=\sigma_\chi u_\chi\abs{z_\chi}.
\]
The subject of this paper is the precise computation of this residual sign,
together with the local-constant and analytic normalizations needed to make the
computation consistent. For a broader cohomological approach to signed Artin
values, see \cite{OpenAISigned}; the Dirichlet-twist arguments below are
independent of that framework.

The sign problem must be separated from two other questions. The modulus
$\abs{z_\chi}$ is not determined by the root number, and a general arithmetic
formula for that modulus is not proved here. Likewise, positive-semidefinite
height regulators carry no sign: a nonzero determinant of a Hermitian height
Gram matrix is positive. Any negative value of $\sigma_\chi$ therefore requires
an oriented or otherwise signed construction, not merely a height Gram
determinant multiplied by positive normalization factors.

\subsection{Main results}

The first group of results concerns normalization. Section
\ref{sec:local} states Deligne's local-constant axioms with equal dimensions in
the induction ratio and with the degree-one Tate integral taken on the shell
\[
 \{y\in K:\abs{y}_K=\mathfrak q^{m+n(\psi)}\}
 =\varpi^{-(m+n(\psi))}\mathcal O^\times .
\]
This shell is essential: replacing $\mathfrak q^{m+n(\psi)}$ by its reciprocal
changes both the additive character and the Gauss sum and can make the displayed
integral vanish. Proposition \ref{prop:local-closed} derives the exact
unramified and ramified formulas from the self-dual measure. The global root
number for Dirichlet twists is then given by the classical formula
\[
 \varepsilon(E,\chi)=\varepsilon_0(f_E)\chi(N_E)\frac{\tau(\chi)^2}{q},
\]
where $\varepsilon_0(f_E)$ is the untwisted newform root number; see Theorem
\ref{thm:twisted-fe}.

Section \ref{sec:afe} proves the approximate functional equation
\[
 L(E,\chi,1)=S(u)+\varepsilon(E,\chi)T(u)\qquad(u>0),
\]
with exponentially convergent series $S(u)$ and $T(u)$. Two distinct splitting
parameters give closed formulas for both $L(E,\chi,1)$ and
$\varepsilon(E,\chi)$ without using either as an input
(Theorem \ref{thm:two-parameter}). Theorem \ref{thm:derivative-kernel}
computes every Taylor coefficient of the completed $L$-function and supplies an
explicit geometric tail estimate. Theorem \ref{thm:derivative-two-parameter}
eliminates each such coefficient and its reflection phase from two splitting
parameters, and Theorem \ref{thm:taylor-recursion} recovers the Taylor
coefficients of the uncompleted $L$-function by a recurrence. Once the
vanishing order is known or independently certified, the interval criterion in
Theorem \ref{thm:interval-sign} determines the residual sign and modulus. The
separate zero-recognition issue involved in discovering an unknown order is not
disguised as a numerical nonvanishing certificate.

Section \ref{sec:units} treats a different normalization issue. For a CM
character field $F$, logarithms of squared embedding moduli of algebraic units
form a full lattice in the trace-zero hyperplane. The resulting orbit space is
a compact torus of dimension $r_2(F)-1$, and a continuous global section of the
unit-scaling quotient cannot exist when this dimension is positive
(Theorems \ref{thm:unit-torus} and \ref{thm:no-section}). Nevertheless,
Theorem \ref{thm:canonical-discontinuous-section} constructs a unique shortest
representative in every orbit and resolves ties lexicographically. This gives a
canonical normalization section without any choice of a lattice basis; the
non-section theorem proves that it is discontinuous in positive dimension.

The main determinant theorem is Theorem \ref{thm:signed-determinant}. Its
hypotheses are deliberately restrictive and explicit:
\begin{itemize}
 \item $\chi$ has odd prime conductor $q$ with $(q,N_E)=1$;
 \item $m=0$ and $z_\chi=L(E,\chi,1)\neq0$;
 \item the modular-symbol integrals have prescribed rational coordinates with
 respect to two real periods.
\end{itemize}
Under these hypotheses, the Birch--Manin formula gives
$z_\chi=\Omega_1A_\chi+\Omega_2B_\chi$ with exact cyclotomic numbers
$A_\chi,B_\chi$. The piecewise multiplier $\lambda_\chi$ in
\eqref{eq:universal-lambda} makes $\lambda_\chi z_\chi$ real for every
reflection phase. Its real and imaginary coordinates form a $2\times2$ real
algebraic matrix whose determinant, in the nondegenerate branch, determines
$\sigma_\chi$ after the periods cancel. Corollary
\ref{cor:determinant-modulus} uses the same elimination to express
$\abs{z_\chi}$ exactly through the determinant, one positive period, and the
reflection multiplier. The collinear branch is proved separately. Under the
additional identity
$\mu_E(1-r)=\overline{\mu_E(r)}$, parity makes exactly one of $A_\chi,B_\chi$
vanish and yields the uniform sign and modulus formulas of Corollaries
\ref{cor:parity-determinant} and \ref{cor:parity-modulus}. At positive order,
Proposition \ref{prop:higher-cuspidal-moments} expresses every completed Taylor
coefficient through exact cuspidal moments. Theorem
\ref{thm:effective-moment-order} proves that an effective exact arithmetic
presentation of these moments determines the vanishing order by a terminating
exact procedure; constructing such a presentation remains a separate problem.

For $E=11\mathrm{a}1$, the required rational period coordinates and parity
identity are established in Section \ref{sec:modular-symbols}. Fourteen
characters are treated in Table \ref{tab:determinant-examples}; seven have
negative residual sign. These examples also show that the positive Hermitian
height-determinant interpretation of the sign problem is false
(Corollary \ref{cor:height-counterexamples}).

Sections \ref{sec:general-phases} and \ref{sec:arithmetic-orientation}
consider the general Artin problem left open in \cite[\S10.2]{OpenAIArtin}.
Theorem \ref{thm:basis-phase} gives an exact phase formula once a leading
coefficient is presented as the archimedean evaluation of a vector in a
one-dimensional coefficient space with a fixed arithmetic basis. Propositions
\ref{prop:period-gauge} and \ref{prop:spectral-gauge} prove that period
comparison isomorphisms and unitary spectral eigenspaces, without such a
normalized basis, cannot supply the residual sign.

For $h^1(A)\otimes\tau$, Proposition
\ref{prop:tensor-real-evaluation} constructs the weight-one fundamental line
and its signed classical evaluation. Theorem
\ref{thm:oriented-tensor-presentation} identifies the single calibration
condition under which an oriented compact-cohomology basis gives every
individual leading coefficient. Proposition
\ref{prop:relative-k1-decomposition} expresses the residual freedom exactly as
an element of $K_1(\ZZ[G])$, while Proposition \ref{prop:tensor-k1-gauge} gives
the corresponding tensor-representation determinant. A potentially abelian
calibration input yields the complete formula in that case; Proposition
\ref{prop:non-cm-scope} proves that Hecke descent does not cover general
non-CM elliptic curves. Lemma \ref{lem:finite-character-interpolation} proves
an integral finite-character interpolation for arbitrary abelian homology.
Combined with Hecke-line nonvanishing, it reduces potentially abelian
calibration at every vanishing order to rank-zero twists (Corollary
\ref{cor:potentially-abelian-rank-reduction}). Proposition
\ref{prop:modular-rank-zero-tests} uses the Rohrlich--Kato theorems to provide
rank-zero twist tests for every modular elliptic curve over $\QQ$, removing
analytic nonvanishing as the obstruction. Theorem
\ref{thm:classical-integral-tests} recalls the classical Mazur--Tate/Fitting
integral calibration tests and their infinitely many valid rank-zero instances.
Proposition \ref{prop:modular-orientation-ratio} identifies the exact remaining
comparison for a prescribed absolute orientation. Proposition
\ref{prop:untwisted-real-calibration} explains why the signed-generator input
for abelian varieties fixes untwisted real evaluation without a second
calibration hypothesis. Proposition
\ref{prop:multiquadratic-signed-gluing} gives integral signed gluing under an
isogeny condition, including non-CM multiquadratic towers at the prime two.
Proposition \ref{prop:cm-invisible-gauge} exhibits the leading-constant freedom
that remains after all CM-transfer tests. A nonreal CM derivative of argument
$\pi/16$ is checked independently in Proposition \ref{prop:cm-nonreal-check}.

\subsection{Scope and notation}

No generalized Riemann hypothesis, unproved rank conjecture, or external
leading-modulus formula is assumed. Classical rank-zero finiteness and integral
results are cited only with their explicit hypotheses. Assertions from the
preprints \cite{OpenAILeading,OpenAIPeriods,OpenAIComparisons} are used only as
explicitly labeled hypotheses or as comparisons, never as unconditional inputs
to the proved Dirichlet-twist results. The modular-symbol determinant theorem
does not apply at positive vanishing order. The analytic sign and modulus
algorithm applies at positive order once that order has been supplied or
independently certified. The signed-generator assertions used for untwisted
real evaluation and multiquadratic gluing are always stated as explicit external
inputs. The two remaining problems, non-potentially-abelian signed tensor
calibration and effective exact arithmetic presentation of higher cuspidal
moments, are stated separately in Section \ref{sec:conclusion}.

Throughout, $f^c(s):=\overline{f(\bar s)}$ denotes Schwarz conjugation,
$\Arg z\in(-\pi,\pi]$ is the principal argument, and $\zeta_n=e^{2\pi i/n}$.
The standard Gauss sum of a primitive Dirichlet character $\chi$ modulo $q$ is
\[
 \tau(\chi):=\sum_{a=1}^{q}\chi(a)e^{2\pi ia/q}.
\]
For Dirichlet twists, the notation is always
\[
 M=N_Eq^2,\qquad C=\frac{\sqrt M}{2\pi},\qquad
 \Lambda(E,\chi,s)=C^s\Gamma(s)L(E,\chi,s).
\]
In the local section only, $K$ is a non-archimedean local field with residue
cardinality $\mathfrak q$, ring of integers $\mathcal O$, and uniformizer
$\varpi$; the residue cardinality $\mathfrak q$ is typeset distinctly from the
Dirichlet conductor $q$.

\section{Classical preliminaries}\label{sec:prelim}

\subsection{Gauss sums and the twisted functional equation}

\begin{lemma}[Primitive Gauss sums]\label{lem:gauss}
Let $\chi$ be a primitive unitary Dirichlet character modulo $q>1$, and put
\[
 \tau(\chi,n):=\sum_{a=1}^{q}\chi(a)e^{2\pi ina/q}.
\]
Then:
\begin{enumerate}
 \item $\tau(\chi,n)=\overline{\chi(n)}\tau(\chi)$ for every integer $n$;
 \item $\abs{\tau(\chi)}^2=q$;
 \item $\overline{\tau(\chi)}=\chi(-1)\tau(\bar\chi)$ and
 $\tau(\chi)\tau(\bar\chi)=\chi(-1)q$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $(n,q)=1$, the substitution $a\mapsto n^{-1}a$ permutes residue classes and
proves (1). If $d=(n,q)>1$, primitivity supplies $b$ with $(b,q)=1$,
$b\equiv1\pmod{q/d}$, and $\chi(b)\neq1$; otherwise $\chi$ would be induced
from modulus $q/d$. Since $nb\equiv n\pmod q$, replacing $a$ by $ba$ gives
$\tau(\chi,n)=\chi(b)\tau(\chi,n)$, and hence $\tau(\chi,n)=0$. This equals
$\overline{\chi(n)}\tau(\chi)$ because $\chi(n)=0$.

For (2), sum $\abs{\tau(\chi,n)}^2$ over $1\leq n\leq q$. Part (1) gives
$\varphi(q)\abs{\tau(\chi)}^2$. Expanding the square and summing first over
$n$ gives $q\varphi(q)$, because
$\sum_{n=1}^{q}e^{2\pi in(a-b)/q}$ is $q$ when $a\equiv b\pmod q$ and zero
otherwise. Cancelling $\varphi(q)$ proves (2).

Finally, replacing $a$ by $-a$ yields
$\overline{\tau(\chi)}=\overline{\chi(-1)}\tau(\bar\chi)
=\chi(-1)\tau(\bar\chi)$. Multiplication by $\tau(\chi)$ and part (2) give
the second identity in (3).
\end{proof}

\begin{theorem}[Functional equation and Gauss-sum root number]
\label{thm:twisted-fe}
Let $E/\QQ$ have conductor $N_E$, and let $\chi$ be primitive of odd prime
conductor $q$ with $(q,N_E)=1$. Put
\[
 \Lambda(E,\chi,s)=C^s\Gamma(s)L(E,\chi,s),\qquad
 C=\frac{\sqrt{N_Eq^2}}{2\pi}.
\]
Then $\Lambda(E,\chi,s)$ is entire and satisfies
\begin{equation}\label{eq:twisted-fe}
 \Lambda(E,\chi,s)=\varepsilon(E,\chi)\Lambda^c(E,\chi,2-s),
 \qquad
 \Lambda^c(E,\chi,u):=\overline{\Lambda(E,\chi,\bar u)}.
\end{equation}
Moreover
\begin{equation}\label{eq:root-gauss}
 \varepsilon(E,\chi)=\varepsilon_0(f_E)\chi(N_E)\frac{\tau(\chi)^2}{q},
 \qquad \abs{\varepsilon(E,\chi)}=1,
\end{equation}
where $\varepsilon_0(f_E)\in\{\pm1\}$ is the root number of the untwisted
newform in the analogous completion $C_f^s\Gamma(s)L(f_E,s)$.
\end{theorem}

\begin{proof}
Modularity identifies $L(E,\chi,s)$ with the $L$-function of the newform
$f_E$ twisted by $\chi$. The coprimality hypothesis gives twisted level
$N_Eq^2$ and nebentypus $\chi^2$. Its contragredient is the twist by
$\bar\chi$, which is precisely the Schwarz-conjugate form used in
$\Lambda^c$. The Hecke--Miyake functional equation
\cite[Theorem 4.3.12]{Miyake} therefore gives entireness and
\[
 \Lambda(E,\chi,s)=\varepsilon(E,\chi)\Lambda^c(E,\chi,2-s).
\]
The same theorem expresses the twisted constant as
$\varepsilon_0(f_E)\chi(-N_E)\tau(\chi)/\tau(\bar\chi)$. Lemma
\ref{lem:gauss}(3) gives
\[
 \frac{\tau(\chi)}{\tau(\bar\chi)}
 =\frac{\tau(\chi)^2}{\tau(\chi)\tau(\bar\chi)}
 =\chi(-1)\frac{\tau(\chi)^2}{q},
\]
and $\chi(-N_E)\chi(-1)=\chi(N_E)$, proving \eqref{eq:root-gauss}.
Lemma \ref{lem:gauss}(2) gives modulus one.
\end{proof}

\begin{lemma}[Root number of $11\mathrm{a}1$]\label{lem:11-root}
For the curve $11\mathrm{a}1$, the untwisted root number is
$\varepsilon_0(f_E)=+1$.
\end{lemma}

\begin{proof}
The curve has squarefree conductor $11$ and multiplicative reduction at $11$,
with newform coefficient $a_{11}=1$. For a weight-two newform of prime level
$N$, the Atkin--Lehner eigenvalue at $N$ is $w_N=-a_N$, and the functional
equation sign is $-w_N$ in the normalization of Theorem
\ref{thm:twisted-fe}; see \cite[Chapter 4]{Miyake}. Thus
$\varepsilon_0(f_E)=-w_{11}=a_{11}=1$.
\end{proof}

\subsection{Self-reflection and the two-ray decomposition}

\begin{theorem}[Two-ray decomposition]\label{thm:two-rays}
Let $L$ be holomorphic near $s=1$, and let $C$ be holomorphic and zero-free
near $1$, real on the real axis, with $C(1)>0$. Suppose that
$\Lambda=CL$ satisfies
$\Lambda(s)=\varepsilon\Lambda^c(2-s)$ near $1$ with
$\abs{\varepsilon}=1$. If $m=\ord_{s=1}L$ and
$z=L^{(m)}(1)/m!\neq0$, then
\begin{equation}\label{eq:self-reflection}
 \frac{z}{\bar z}=(-1)^m\varepsilon=:\mu.
\end{equation}
Define $u=e^{i\Arg(\mu)/2}$. Then $u^2=\mu$, and there is a unique
$\sigma\in\{\pm1\}$ such that
\begin{equation}\label{eq:two-rays}
 z=\sigma u\abs{z},\qquad \bar u z=\sigma\abs{z}.
\end{equation}
If $\mu\neq-1$, one may equivalently take
$u=(1+\mu)/\abs{1+\mu}$.
\end{theorem}

\begin{proof}
Near $s=1$, write $L(s)=(s-1)^mF(s)$ with $F$ holomorphic and
$F(1)=z\neq0$. Comparing the coefficient of $(s-1)^m$ in
$\Lambda=CL$ gives $\Lambda^{(m)}(1)/m!=C(1)z$. Set $s=1+w$ in the
functional equation. Since
\[
 \frac{d^n}{dw^n}\overline{\Lambda(1-\bar w)}\Big|_{w=0}
 =(-1)^n\overline{\Lambda^{(n)}(1)},
\]
comparison of the lowest nonzero Taylor coefficients yields
\[
 C(1)z=(-1)^m\varepsilon C(1)\bar z.
\]
Cancelling $C(1)>0$ proves \eqref{eq:self-reflection}.

The definition of $u$ gives $u^2=\mu$ and $\abs{u}=1$. Consequently
\[
 \frac{\bar u z}{\overline{\bar u z}}
 =u^{-2}\frac{z}{\bar z}=\mu^{-1}\mu=1.
\]
Thus $\bar uz$ is a nonzero real number of modulus $\abs z$, proving
\eqref{eq:two-rays} and uniqueness. If $\mu\neq-1$, write
$\mu=e^{i\phi}$ with $-\pi<\phi<\pi$. Then
$1+\mu=2\cos(\phi/2)e^{i\phi/2}$ and $\cos(\phi/2)>0$, so the fraction
$(1+\mu)/\abs{1+\mu}$ has the same argument and modulus as $u$.
\end{proof}

\begin{corollary}[Conjugate orbit product]\label{cor:orbit-product}
In the notation of Theorem \ref{thm:two-rays},
\[
 z^2=\mu\abs z^2.
\]
The modulus $\abs z$ and the reflection phase $\mu$ do not determine
$\sigma$: both $z$ and $-z$ have the same modulus, the same ratio
$z/\bar z$, and the same square.
\end{corollary}

\begin{proof}
Since $\bar z=\abs z^2/z$, substitution into $z/\bar z=\mu$ gives
$z^2=\mu\abs z^2$. Replacing $z$ by $-z$ leaves $\abs z$, $z/\bar z$, and
$z^2$ unchanged but reverses $\sigma$ in \eqref{eq:two-rays}.
\end{proof}

\section{Degree-one local constants}\label{sec:local}

\subsection{Normalized definitions}

Let $K$ be a non-archimedean local field with finite residue field of
cardinality $\mathfrak q$. Let $\mathcal O$ be its ring of integers,
$\varpi$ a uniformizer, and $v$ the valuation normalized by
$v(\varpi)=1$. The multiplicative absolute value is
$\abs{x}_K=\mathfrak q^{-v(x)}$.

For a continuous quasi-character $\chi:K^\times\to\CC^\times$, its conductor
exponent $m=\cond(\chi)$ is the least integer $m\geq0$ such that $\chi$ is
trivial on $U^{(m)}$, where $U^{(0)}=\mathcal O^\times$ and
$U^{(m)}=1+\varpi^m\mathcal O$ for $m\geq1$. For a nontrivial continuous
additive character $\psi:K\to S^1$, its level $n=n(\psi)$ is the largest
integer such that $\psi$ is trivial on $\varpi^{-n}\mathcal O$. The self-dual
Haar measure $dx_\psi$ is normalized by
\begin{equation}\label{eq:self-dual-measure}
 \vol_{dx_\psi}(\mathcal O)=\mathfrak q^{-n/2}.
\end{equation}

For smooth virtual characters $\theta$ of the local Weil group, Deligne's
local constant $E(\theta,\psi,dx)$ satisfies the following axioms
\cite{Deligne1973,Tate1977}:
\begin{enumerate}[label=\textup{(E\arabic*)},leftmargin=3.2em]
 \item $E(\theta,\psi,dx)\neq0$.
 \item $E$ is invariant under conjugation and under field isomorphisms.
 \item $E(\theta+\theta',\psi,dx)=E(\theta,\psi,dx)E(\theta',\psi,dx)$.
 \item For every real $a>0$,
 $E(\theta,\psi,a\,dx)=a^{\dim\theta}E(\theta,\psi,dx)$.
 \item If $K'/K$ is finite and $\psi'=\psi\circ\Tr_{K'/K}$, then for smooth
 characters $\theta,\theta'$ of $W_{K'}$ \textbf{of equal dimension},
 \begin{multline*}
  E(\Ind_{W_{K'}}^{W_K}\theta,\psi,dx_K)E(\theta',\psi',dx_{K'})\\
  =E(\Ind_{W_{K'}}^{W_K}\theta',\psi,dx_K)E(\theta,\psi',dx_{K'}).
 \end{multline*}
 The equal-dimension condition is necessary because the two sides scale by
 $a^{\dim\theta}$ and $a^{\dim\theta'}$ when $dx_{K'}$ is replaced by
 $a\,dx_{K'}$.
 \item In degree one, with $\theta_\chi$ the Weil character attached to
 $\chi$, $E(\theta_\chi,\psi,dx)$ is the Tate constant. If $m=0$ and
 $dx=dx_\psi$, this constant is
 $\chi(\varpi)^n\mathfrak q^{n/2}$. If $m\geq1$ and $N=m+n$, it is
 \begin{equation}\label{eq:tate-integral}
  \int_{\abs{y}_K=\mathfrak q^{N}}\chi(y)^{-1}\psi(y)\,dx(y).
 \end{equation}
\end{enumerate}
The shell in \eqref{eq:tate-integral} is
$\varpi^{-N}\mathcal O^\times$, since
$\abs{\varpi^{-N}}_K=\mathfrak q^N$. It is not the shell
$\abs y_K=\mathfrak q^{-N}$.

\subsection{Closed forms and the normalization shape law}

\begin{proposition}[Degree-one closed forms]\label{prop:local-closed}
Let $dx_\psi$ satisfy \eqref{eq:self-dual-measure}, and write $n=n(\psi)$,
$m=\cond(\chi)$, and $N=m+n$.
\begin{enumerate}
 \item If $m=0$, then
 \begin{equation}\label{eq:local-unramified}
  E(\theta_\chi,\psi,dx_\psi)=\chi(\varpi)^n\mathfrak q^{n/2}.
 \end{equation}
 \item If $m\geq1$, then
 \begin{equation}\label{eq:local-ramified}
  E(\theta_\chi,\psi,dx_\psi)
  =\mathfrak q^{n/2}\chi(\varpi)^N
  \sum_{u\in(\mathcal O/\varpi^m\mathcal O)^\times}
  \chi(u)^{-1}\psi(\varpi^{-N}u),
 \end{equation}
 where $\chi(u)$ is evaluated on any unit lift.
\end{enumerate}
\end{proposition}

\begin{proof}
For part (1), the normalization is verified by a zeta-integral calculation.
Write $\chi^\vee=\chi^{-1}\abs{\,\cdot\,}_K$ and let $d^\times x$ be any
multiplicative Haar measure. For an unramified $\chi$, put
$L(\chi)=(1-\chi(\varpi))^{-1}$. Take
$f=\mathbf 1_{\varpi^{-n}\mathcal O}$. Since $\psi$ is trivial exactly on
$\varpi^{-n}\mathcal O$ among the lattices $\varpi^k\mathcal O$, its Fourier
transform is
\[
 \widehat f=\vol(\varpi^{-n}\mathcal O)\mathbf 1_{\mathcal O}
 =\mathfrak q^{n/2}\mathbf 1_{\mathcal O}.
\]
Decomposing the two zeta integrals into the shells
$\varpi^k\mathcal O^\times$ gives, in the region of absolute convergence,
\[
 \frac{Z(f,\chi)}{L(\chi)}
 =\chi(\varpi)^{-n}\vol_{d^\times x}(\mathcal O^\times),
 \qquad
 \frac{Z(\widehat f,\chi^\vee)}{L(\chi^\vee)}
 =\mathfrak q^{n/2}\vol_{d^\times x}(\mathcal O^\times).
\]
Tate's local functional equation says that the second ratio is
$E(\theta_\chi,\psi,dx_\psi)$ times the first. Cancellation of the common
positive volume proves \eqref{eq:local-unramified}.

For part (2), first note that
\[
 S_N:=\{y:\abs y_K=\mathfrak q^N\}=\varpi^{-N}\mathcal O^\times .
\]
Reduction modulo $\varpi^m$ identifies
$\mathcal O^\times/(1+\varpi^m\mathcal O)$ with
$(\mathcal O/\varpi^m\mathcal O)^\times$. Since
$u(1+\varpi^m\mathcal O)=u+\varpi^m\mathcal O$ for every unit $u$, there is a
disjoint decomposition
\[
 S_N=\bigsqcup_{u\in(\mathcal O/\varpi^m\mathcal O)^\times}
 \bigl(\varpi^{-N}u+\varpi^{m-N}\mathcal O\bigr).
\]
Translation invariance and the decomposition of $\mathcal O$ into
$\mathfrak q$ cosets modulo $\varpi$ imply
$\vol(\varpi^k\mathcal O)=\mathfrak q^{-k}\vol(\mathcal O)$ for every integer
$k$. Taking $k=m-N=-n$ and using \eqref{eq:self-dual-measure}, each summand
has measure $\mathfrak q^{n/2}$.

The integrand is constant on each coset. Indeed, if
$u'=u(1+\varpi^mv)$ with $v\in\mathcal O$, then $\chi(u')=\chi(u)$ by the
definition of $m$, and
\[
 \varpi^{-N}u'-\varpi^{-N}u
 =\varpi^{-N+m}uv=\varpi^{-n}uv
 \in\varpi^{-n}\mathcal O,
\]
so $\psi$ has the same value at the two points. Moreover
$\chi(\varpi^{-N}u)^{-1}=\chi(\varpi)^N\chi(u)^{-1}$. Summing the constant
value on each coset, multiplied by its measure, gives
\eqref{eq:local-ramified}.
\end{proof}

\begin{corollary}[Normalization shape law]\label{cor:shape-law}
For $s\in\CC$, put $\chi_s(x):=\chi(x)\abs x_K^s$. Then
$\cond(\chi_s)=\cond(\chi)$ and
\begin{equation}\label{eq:shape-law}
 E(\theta_{\chi_s},\psi,dx_\psi)
 =\mathfrak q^{-Ns}E(\theta_\chi,\psi,dx_\psi),
 \qquad N=\cond(\chi)+n(\psi).
\end{equation}
\end{corollary}

\begin{proof}
Since $\abs{\mathcal O^\times}_K=1$, the restrictions of $\chi_s$ and $\chi$
to $\mathcal O^\times$ agree, proving the conductor assertion. Also
$\chi_s(\varpi)=\chi(\varpi)\mathfrak q^{-s}$. In the unramified case,
substitute this into \eqref{eq:local-unramified}. In the ramified case,
substitute it into \eqref{eq:local-ramified} and use
$\chi_s(u)=\chi(u)$ on unit representatives. In both cases the only new
factor is $\mathfrak q^{-Ns}$.
\end{proof}

\begin{proposition}[Nonvanishing in the ramified unitary case]
\label{prop:local-nonzero}
If $\chi$ is unitary and $m\geq1$, the sum in \eqref{eq:local-ramified} is
nonzero. More precisely, its modulus is $\mathfrak q^{m/2}$.
\end{proposition}

\begin{proof}
The additive character $u\mapsto\psi(\varpi^{-N}u)$ on
$R=\mathcal O/\varpi^m\mathcal O$ is primitive: if it were trivial modulo
$\varpi^{m-1}$, then $\psi$ would be trivial on
$\varpi^{-N+m-1}\mathcal O=\varpi^{-n-1}\mathcal O$, contradicting
maximality of $n$. Likewise $\chi$ is a primitive multiplicative character
because its conductor is exactly $m$.

For $x\in R$, define
\[
 G(x):=\sum_{u\in R^\times}\chi(u)^{-1}\psi(\varpi^{-N}ux).
\]
If $x\in R^\times$, the substitution $u\mapsto ux^{-1}$ gives
$G(x)=\chi(x)G(1)$. If $x$ has valuation $r$ with $1\leq r<m$, primitivity
of $\chi$ supplies $b\in1+\varpi^{m-r}\mathcal O$ with $\chi(b)\neq1$.
Replacing $u$ by $ub$ leaves $\psi(\varpi^{-N}ux)$ unchanged, because
$x(b-1)\in\varpi^m\mathcal O$ and $\psi$ is trivial on
$\varpi^{-N+m}\mathcal O=\varpi^{-n}\mathcal O$. Hence
$G(x)=\chi(b)^{-1}G(x)$, so $G(x)=0$. The same substitution argument with
any $b$ satisfying $\chi(b)\neq1$ gives $G(x)=0$ when $x$ has valuation at
least $m$.

Expanding squares and summing first over $x\in R$ therefore yields
\[
 \mathfrak q^m\#R^\times
 =\sum_{x\in R}\abs{G(x)}^2
 =\#R^\times\,\abs{G(1)}^2.
\]
Since $\#R^\times\neq0$, $\abs{G(1)}^2=\mathfrak q^m$. The nonzero scalar
factors in \eqref{eq:local-ramified} preserve nonvanishing.
\end{proof}

\subsection{A quadratic local and global example}\label{subsec:quadratic-example}

Take $K=\QQ_3$, $\mathfrak q=3$, $\varpi=3$, and $\psi$ trivial on $\ZZ_3$
with $\psi(1/3)=e^{2\pi i/3}$. Thus $n=0$. Let $\chi$ be the quadratic
character with $\chi(1)=1$, $\chi(2)=-1$ on $\ZZ_3^\times$, normalized by
$\chi(3)=1$. Then $m=N=1$, and Proposition \ref{prop:local-closed} gives
\begin{equation}\label{eq:quadratic-local-gauss}
 E(\theta_\chi,\psi,dx_\psi)
 =\sum_{u=1,2}\chi(u)^{-1}\psi(u/3)
 =e^{2\pi i/3}-e^{4\pi i/3}=i\sqrt3\neq0.
\end{equation}
The shell here is $\abs y_3=3$, namely $3^{-1}\ZZ_3^\times$. On the incorrect
shell $3\ZZ_3^\times$ the additive character would be trivial, and multiplying
the integration variable by $2$ would change the sign of the quadratic
character; the resulting integral would indeed cancel to zero and could not
satisfy (E1).

For the global comparison, let $E=11\mathrm{a}1$ and let $\chi_3$ be the
primitive quadratic Dirichlet character modulo $3$. Lemma \ref{lem:11-root}
gives $\varepsilon_0(f_E)=1$. Since $\chi_3(11)=-1$ and
$\tau(\chi_3)^2=-3$, Theorem \ref{thm:twisted-fe} yields
\begin{equation}\label{eq:quadratic-global-root}
 \varepsilon(E,\chi_3)
 =1\cdot(-1)\cdot\frac{-3}{3}=+1.
\end{equation}
The nonzero local Gauss sum \eqref{eq:quadratic-local-gauss} and the global
root number \eqref{eq:quadratic-global-root} are therefore consistent with
the functional equation.

\section{Approximate functional equations and sign certificates}
\label{sec:afe}

\subsection{Coefficient bounds and theta duality}

Keep the notation of Theorem \ref{thm:twisted-fe}, and put
$b_n=a_n(E)\chi(n)$.

\begin{lemma}[Coefficient bounds]\label{lem:coefficients}
For every $n\geq1$,
\begin{equation}\label{eq:coefficient-bound}
 \abs{a_n(E)}\leq d(n)\sqrt n,\qquad \abs{b_n}\leq d(n)\sqrt n,
 \qquad \abs{b_n/n}\leq2,
\end{equation}
where $d(n)$ is the divisor-counting function. Consequently the Dirichlet
series for $L(E,\chi,s)$ converges absolutely for $\RE s>2$.
\end{lemma}

\begin{proof}
At a good prime, the Frobenius roots $\alpha_p,\beta_p$ have product $p$ and
modulus $\sqrt p$, and
$a_{p^k}=\sum_{j=0}^{k}\alpha_p^j\beta_p^{k-j}$ by the recurrence
$a_{p^{k+1}}=a_pa_{p^k}-pa_{p^{k-1}}$. Hence
$\abs{a_{p^k}}\leq(k+1)p^{k/2}$. At a bad prime the local factor has degree
at most one and the same estimate holds. Multiplicativity gives the first
inequality. Since $\abs{\chi(n)}\leq1$, the second follows. Pairing divisors
$d\leftrightarrow n/d$ shows $d(n)\leq2\sqrt n$, which gives the third.
Absolute convergence follows by comparison with $\zeta(\RE s-1)$.
\end{proof}

Define, for $t>0$,
\[
 \vartheta(t):=\sum_{n=1}^{\infty}b_ne^{-nt/C},\qquad
 \bar\vartheta(t):=\sum_{n=1}^{\infty}\bar b_ne^{-nt/C}.
\]
Both series converge absolutely by Lemma \ref{lem:coefficients}.

\begin{theorem}[Theta duality]\label{thm:theta-duality}
For every $t>0$,
\begin{equation}\label{eq:theta-duality}
 \vartheta(t)=\varepsilon(E,\chi)t^{-2}\bar\vartheta(1/t).
\end{equation}
\end{theorem}

\begin{proof}
For $\RE s>2$, absolute convergence and the substitution $r=nt/C$ give
\begin{equation}\label{eq:theta-mellin}
 \int_0^\infty\vartheta(t)t^{s-1}\,dt
 =\sum_{n=1}^{\infty}b_n\Gamma(s)(C/n)^s
 =\Lambda(E,\chi,s).
\end{equation}
The inverse Mellin formula for the Gamma function is
\[
 e^{-x}=\frac1{2\pi i}\int_{c-i\infty}^{c+i\infty}\Gamma(u)x^{-u}\,du
 \qquad(x>0,\ c>0),
\]
as follows by shifting the contour to $\RE u=-N-\frac12$ and summing the
residues $(-1)^k x^k/k!$. The vertical and horizontal contour errors vanish
by the standard Gamma estimates; see \cite[Appendix A]{IK2004}.

Vertical Gamma decay, the functional equation \eqref{eq:twisted-fe}, and the
standard Phragm\'en--Lindel\"of bounds for newform $L$-functions
\cite[Chapter 5]{IK2004} permit the line $\RE s=5/2$ in
\eqref{eq:theta-mellin} to be shifted to $\RE s=-5/2$. On the new line,
replace $\Lambda(E,\chi,s)$ by
$\varepsilon(E,\chi)\Lambda^c(E,\chi,2-s)$, expand the absolutely convergent
Dirichlet series, and put $u=2-s$. Inverse Mellin inversion then gives
$\varepsilon(E,\chi)t^{-2}\bar\vartheta(1/t)$. Equality of the two contour
integrals proves \eqref{eq:theta-duality}.
\end{proof}

\subsection{The two-parameter central-value formula}

For $u>0$, define
\begin{equation}\label{eq:S-T}
 S(u):=\sum_{n=1}^{\infty}\frac{b_n}{n}e^{-nu/C},\qquad
 T(u):=\sum_{n=1}^{\infty}\frac{\bar b_n}{n}e^{-n/(uC)}.
\end{equation}
Let $S_N,T_N$ denote their $N$-th partial sums.

\begin{lemma}[Geometric tails]\label{lem:central-tails}
For every $N\geq1$ and $u>0$,
\begin{equation}\label{eq:central-tail-bounds}
 \abs{S(u)-S_N(u)}\leq
 \rho_S(N,u):=\frac{2e^{-(N+1)u/C}}{1-e^{-u/C}},
\end{equation}
and
\[
 \abs{T(u)-T_N(u)}\leq
 \rho_T(N,u):=\frac{2e^{-(N+1)/(uC)}}{1-e^{-1/(uC)}}.
\]
\end{lemma}

\begin{proof}
Lemma \ref{lem:coefficients} gives $\abs{b_n/n}\leq2$. Each tail is therefore
bounded by a geometric series with first term $2e^{-(N+1)y}$ and ratio
$e^{-y}$, where $y=u/C$ or $y=1/(uC)$.
\end{proof}

\begin{theorem}[Approximate functional equation]\label{thm:afe}
For every $s\in\CC$ and $u>0$,
\begin{multline}\label{eq:afe-general}
 \Lambda(E,\chi,s)
 =\sum_{n=1}^{\infty}b_n(C/n)^s\Gamma(s,nu/C)\\
 +\varepsilon(E,\chi)\sum_{n=1}^{\infty}
 \bar b_n(C/n)^{2-s}\Gamma(2-s,n/(uC)),
\end{multline}
where $\Gamma(a,x)=\int_x^\infty e^{-r}r^{a-1}\,dr$. Both series converge
locally uniformly absolutely on compact subsets of $\CC$. In particular,
\begin{equation}\label{eq:central-afe}
 L(E,\chi,1)=S(u)+\varepsilon(E,\chi)T(u)\qquad(u>0).
\end{equation}
\end{theorem}

\begin{proof}
Assume first $\RE s>2$ and split \eqref{eq:theta-mellin} at $t=u$. The part
$u\leq t<\infty$ is the first series in \eqref{eq:afe-general}. For
$0<t<u$, put $t=1/v$ and apply Theorem \ref{thm:theta-duality}:
\[
 \int_0^u\vartheta(t)t^{s-1}\,dt
 =\varepsilon(E,\chi)\int_{1/u}^{\infty}\bar\vartheta(v)v^{1-s}\,dv.
\]
Termwise integration gives the second series. Tonelli's theorem justifies
all interchanges because the coefficient and exponential bounds are absolute.

For fixed $u$, incomplete Gamma tails decay exponentially in $n$ uniformly
for $s$ in a compact set, while $(C/n)^s$ and $(C/n)^{2-s}$ have at most
polynomial growth in $n$. The two series therefore converge locally uniformly
absolutely and define entire functions. They agree with the entire function
$\Lambda$ on $\RE s>2$, and hence on $\CC$ by the identity theorem.

At $s=1$, use $\Gamma(1,x)=e^{-x}$ and $\Gamma(1)=1$. Then
$\Lambda(E,\chi,1)=C(S(u)+\varepsilon T(u))$ and also
$\Lambda(E,\chi,1)=CL(E,\chi,1)$; cancelling $C$ gives
\eqref{eq:central-afe}.
\end{proof}

\begin{theorem}[Two-parameter elimination]\label{thm:two-parameter}
Let $u_1,u_2>0$ be distinct, and put $S_i=S(u_i)$ and $T_i=T(u_i)$. If
$T_1\neq T_2$, then
\begin{equation}\label{eq:eliminated-epsilon}
 \varepsilon(E,\chi)=\frac{S_2-S_1}{T_1-T_2}
\end{equation}
and
\begin{equation}\label{eq:eliminated-central}
 L(E,\chi,1)=\frac{S_2T_1-S_1T_2}{T_1-T_2}
 =S_1+\varepsilon(E,\chi)T_1.
\end{equation}
A computable sufficient condition for $T_1\neq T_2$ is
\begin{equation}\label{eq:denominator-test}
 \abs{T_N(u_1)-T_N(u_2)}>
 \rho_T(N,u_1)+\rho_T(N,u_2).
\end{equation}
\end{theorem}

\begin{proof}
Equation \eqref{eq:central-afe} at $u_1,u_2$ gives
$S_1+\varepsilon T_1=S_2+\varepsilon T_2$. Solving for $\varepsilon$ proves
\eqref{eq:eliminated-epsilon}; substitution into $S_1+\varepsilon T_1$ gives
\eqref{eq:eliminated-central}. If $\delta_i=T_i-T_N(u_i)$, Lemma
\ref{lem:central-tails} and the triangle inequality give
\[
 \abs{T_1-T_2}\geq\abs{T_N(u_1)-T_N(u_2)}
 -\abs{\delta_1}-\abs{\delta_2}>0
\]
under \eqref{eq:denominator-test}.
\end{proof}

The formula \eqref{eq:central-afe} is valid whether or not $L(E,\chi,1)$
vanishes. The residual sign $\sigma_\chi$ of Theorem \ref{thm:two-rays} is
defined only when that central value is nonzero.

\subsection{Arbitrary vanishing order}

For an integer $j\geq0$ and $x>0$, define
\begin{equation}\label{eq:moment-kernel}
 K_j(x):=\int_x^\infty e^{-r}(\log r)^j\,dr
 =\frac{d^j}{da^j}\Gamma(a,x)\Big|_{a=1}.
\end{equation}
Differentiation under the integral is justified by local uniform convergence
in $a$.

\begin{lemma}[Kernel estimates]\label{lem:kernel-estimates}
For $x\geq1$ and $j\geq1$,
\begin{equation}\label{eq:kernel-bound}
 K_0(x)=e^{-x},\qquad
 K_j(x)\leq2e^{-x/2}(2j/e)^j.
\end{equation}
Also $K_1(x)=e^{-x}\log x+E_1(x)$, where
$E_1(x)=\int_x^\infty e^{-r}r^{-1}\,dr$.
\end{lemma}

\begin{proof}
For $r\geq1$, $(\log r)^j\leq r^j$. The maximum of $r^je^{-r/2}$ occurs at
$r=2j$ and equals $(2j/e)^j$. Hence
$K_j(x)\leq(2j/e)^j\int_x^\infty e^{-r/2}\,dr$, proving the bound.
Integration by parts gives the formula for $K_1$.
\end{proof}

\begin{theorem}[Derivative-kernel formula and tails]
\label{thm:derivative-kernel}
Let $k\geq0$ be an arbitrary integer. Put
$\ell_n=\log(C/n)$, $x_{1,n}=nu/C$, and $x_{2,n}=n/(uC)$, and define
\begin{multline}\label{eq:derivative-kernel}
 d_k:=\frac{\Lambda^{(k)}(E,\chi,1)}{k!\,C}
 =\sum_{n=1}^{\infty}\frac{b_n}{n}
 \sum_{j=0}^{k}\frac{\ell_n^{k-j}K_j(x_{1,n})}{j!(k-j)!}\\
 +\varepsilon(E,\chi)(-1)^k\sum_{n=1}^{\infty}\frac{\bar b_n}{n}
 \sum_{j=0}^{k}\frac{\ell_n^{k-j}K_j(x_{2,n})}{j!(k-j)!}.
\end{multline}
If $k=m=\ord_{s=1}L(E,\chi,s)$, then
$d_k=z_\chi=L^{(m)}(E,\chi,1)/m!$. Let $Z_{k,N}(u)$ be the sum of both
series truncated at $n=N$. Define
\[
 A_C:=1+\abs{\log C},\qquad
 \kappa_0:=\frac1{2C}\min\{u,u^{-1}\},\qquad
 B_k:=4(A_C+1)^k\sum_{j=0}^{k}\frac{(2j/e)^j}{j!(k-j)!},
\]
with $0^0=1$, and choose $N_0\geq\max\{C/u,uC\}$. For every $N\geq N_0$,
\begin{equation}\label{eq:derivative-tail}
 \abs{d_k-Z_{k,N}(u)}
 \leq2B_k\Bigl(1+\frac{2k}{e\kappa_0}\Bigr)^k
 \frac{e^{-\kappa_0(N+1)/2}}{1-e^{-\kappa_0/2}}.
\end{equation}
\end{theorem}

\begin{proof}
Differentiate \eqref{eq:afe-general} $k$ times at $s=1$; local uniform
convergence justifies termwise differentiation. In the first branch,
\[
 \frac1{k!}\frac{d^k}{ds^k}(C/n)^s\Gamma(s,x_{1,n})\Big|_{s=1}
 =\frac{C}{n}\sum_{j=0}^{k}
 \frac{\ell_n^{k-j}K_j(x_{1,n})}{j!(k-j)!}.
\]
Dividing by $C$ gives the first sum. For the second, put $w=2-s$ and use
$d/ds=-d/dw$; this produces the factor $(-1)^k$ and the second sum. No
vanishing of derivatives of $L$ is used. If $k$ is the actual order $m$,
Leibniz's rule for $\Lambda=C^s\Gamma(s)L$ gives
$\Lambda^{(m)}(E,\chi,1)=m!\,C\,z_\chi$, because all lower derivatives of $L$
vanish at $1$.

For the tail, $N\geq N_0$ ensures $x_{1,n},x_{2,n}\geq1$ for all $n>N$, so
Lemma \ref{lem:kernel-estimates} applies. Moreover
$\abs{\ell_n}\leq(A_C+1)n$ and $\abs{b_n/n}\leq2$. Applying
\eqref{eq:kernel-bound} to each branch and summing over $j$ bounds each
branch by
\[
 B_k\sum_{n>N}n^ke^{-\kappa_0 n}.
\]
Finally, $n^ke^{-\kappa_0n/2}\leq(2k/(e\kappa_0))^k$ for $k\geq1$, while for
$k=0$ the left side is $1$. Summing the remaining geometric series and adding
the two branch bounds gives \eqref{eq:derivative-tail}.
\end{proof}

For every $k\geq0$, write $P_k(u)$ and $Q_k(u)$ for the first and second
series on the right of \eqref{eq:derivative-kernel}, with the factor
$\varepsilon(E,\chi)(-1)^k$ omitted from the second. Thus
\begin{equation}\label{eq:derivative-branches}
 d_k=P_k(u)+\eta_{\chi,k}Q_k(u),\qquad
 \eta_{\chi,k}:=(-1)^k\varepsilon(E,\chi).
\end{equation}
Let $P_{k,N}(u)$ and $Q_{k,N}(u)$ be their $N$-th partial sums. For
$N\geq N_0$, define the one-branch error bound
\begin{equation}\label{eq:one-branch-tail}
 \rho_k(N,u):=B_k\Bigl(1+\frac{2k}{e\kappa_0}\Bigr)^k
 \frac{e^{-\kappa_0(N+1)/2}}{1-e^{-\kappa_0/2}}.
\end{equation}
The proof of Theorem \ref{thm:derivative-kernel} gives
\begin{equation}\label{eq:branch-enclosures}
 \abs{P_k(u)-P_{k,N}(u)}\leq\rho_k(N,u),\qquad
 \abs{Q_k(u)-Q_{k,N}(u)}\leq\rho_k(N,u).
\end{equation}

\begin{theorem}[Two-parameter elimination at arbitrary order]
\label{thm:derivative-two-parameter}
Let $k\geq0$ be arbitrary, and let $u_1,u_2>0$. Put
$P_i=P_k(u_i)$ and $Q_i=Q_k(u_i)$. If $Q_1\neq Q_2$, then
\begin{equation}\label{eq:derivative-elimination}
 \eta_{\chi,k}=\frac{P_2-P_1}{Q_1-Q_2},\qquad
 d_k=\frac{P_2Q_1-P_1Q_2}{Q_1-Q_2}.
\end{equation}
Consequently $\varepsilon(E,\chi)=(-1)^k\eta_{\chi,k}$ is also determined
without being used as an input. If $k=m=\ord_{s=1}L(E,\chi,s)$, the second
formula is the leading coefficient $z_\chi$. For
$N\geq\max\{C/u_1,u_1C,C/u_2,u_2C\}$, a certified sufficient condition for
$Q_1\neq Q_2$ is
\begin{equation}\label{eq:derivative-denominator-test}
 \abs{Q_{k,N}(u_1)-Q_{k,N}(u_2)}>
 \rho_k(N,u_1)+\rho_k(N,u_2).
\end{equation}
\end{theorem}

\begin{proof}
Equation \eqref{eq:derivative-branches} at $u_1,u_2$ gives
$P_1+\eta_{\chi,k}Q_1=P_2+\eta_{\chi,k}Q_2$. Solving this affine equation
proves the first formula in \eqref{eq:derivative-elimination}; substitution
into $P_1+\eta_{\chi,k}Q_1$ proves the second. The root-number assertion
follows from the definition of $\eta_{\chi,k}$. If
$\delta_i=Q_i-Q_{k,N}(u_i)$, then \eqref{eq:branch-enclosures} and the triangle
inequality give
\[
 \abs{Q_1-Q_2}\geq
 \abs{Q_{k,N}(u_1)-Q_{k,N}(u_2)}-\abs{\delta_1}-\abs{\delta_2}>0
\]
under \eqref{eq:derivative-denominator-test}.
\end{proof}

\begin{corollary}[Certified completed Taylor coefficients]
\label{cor:arbitrary-order-algorithm}
Assume that \eqref{eq:derivative-denominator-test} holds for a pair $u_1,u_2$
and some $N$. Then finite truncations of the four series $P_k,Q_k$ at
$u_1,u_2$, followed by complex interval evaluation of
\eqref{eq:derivative-elimination}, give arbitrarily tight enclosures of $d_k$.
The same computation encloses $\eta_{\chi,k}$ and hence the root number. If
$k$ is the actual vanishing order, these are enclosures of $z_\chi$.
\end{corollary}

\begin{proof}
Each truncation error is at most $\rho_k(N,u_i)$ by
\eqref{eq:branch-enclosures}, and these bounds tend to zero geometrically as
$N\to\infty$. The denominator $Q_1-Q_2$ is nonzero by Theorem
\ref{thm:derivative-two-parameter}. Inclusion-monotone interval arithmetic for
the four basic arithmetic operations in \eqref{eq:derivative-elimination}
therefore gives enclosures whose diameters tend to zero. Intersecting successive
rectangles gives nested enclosures with the same limit.
\end{proof}

\begin{theorem}[Taylor recursion and order certificates]
\label{thm:taylor-recursion}
For $j\geq0$, define
\begin{equation}\label{eq:completed-taylor-coefficients}
 h_j:=\frac1{j!}\sum_{a=0}^{j}\binom ja
 (\log C)^{j-a}\Gamma^{(a)}(1),
\end{equation}
and put $\ell_k(L):=L^{(k)}(E,\chi,1)/k!$. Then $h_0=1$ and, for every
$k\geq0$,
\begin{equation}\label{eq:taylor-recursion}
 d_k=\sum_{j=0}^{k}h_j\ell_{k-j}(L),\qquad
 \ell_k(L)=d_k-\sum_{j=1}^{k}h_j\ell_{k-j}(L).
\end{equation}
In particular, if $m=\ord_{s=1}L(E,\chi,s)$, then
$\ell_0(L)=\cdots=\ell_{m-1}(L)=0$ and $\ell_m(L)=z_\chi$. If exact arguments
prove these lower vanishing identities and a rigorous enclosure of
$\ell_m(L)$ excludes zero, then the order is certified to be $m$.
\end{theorem}

\begin{proof}
Since $\Gamma(1)=1$,
\[
 \frac{\Lambda(E,\chi,s)}C
 =C^{s-1}\Gamma(s)L(E,\chi,s).
\]
The Taylor coefficient of $C^{s-1}\Gamma(s)$ at $s=1$ with index $j$ is
exactly $h_j$, by Leibniz's rule. Comparing coefficients of $(s-1)^k$ gives
the first identity in \eqref{eq:taylor-recursion}; isolating $\ell_k(L)$
gives the recurrence. The assertion about an actual order is the definition of
that order. Exact lower vanishing together with a certified nonzero value at
index $m$ proves both required parts of that definition.
\end{proof}

The expression \eqref{eq:completed-taylor-coefficients} reduces rigorous
enclosures of the constants $h_j$ to rigorous enclosures of the classical
constants $\Gamma^{(a)}(1)$. Given such enclosures,
\eqref{eq:taylor-recursion} is compatible with inclusion-monotone interval
arithmetic. By contrast, an enclosure of a coefficient that merely approaches
zero does not prove exact vanishing. Thus the recursion computes every Taylor
coefficient without knowing the order in advance, while discovery of the exact
order additionally requires zero-recognition input for the preceding
coefficients.

The restriction $N\geq N_0$ is essential for the displayed proof: the kernel
estimate \eqref{eq:kernel-bound} is stated for $x\geq1$. Smaller truncation
indices can be treated by bounding the finitely many terms with $x<1$
separately.

\subsection{Interval sign certificates}

\begin{theorem}[Interval criterion for the residual sign at arbitrary order]
\label{thm:interval-sign}
Let $m=\ord_{s=1}L(E,\chi,s)$ be arbitrary, assume $z_\chi\neq0$, and let
$\mu_\chi,u_\chi,\sigma_\chi$ be as in Theorem \ref{thm:two-rays}. Suppose that
complex rectangle intervals
$\mathbf z$ and $\mathbf u$ contain $z_\chi$ and $u_\chi$, respectively.
Form $\mathbf w=\overline{\mathbf u}\,\mathbf z$ by inclusion-monotone complex
interval arithmetic, and let $[w_-,w_+]$ be its real-part interval. Then:
\begin{enumerate}
 \item if $w_->0$, then $\sigma_\chi=+1$ and
 $\abs{z_\chi}\in[w_-,w_+]$;
 \item if $w_+<0$, then $\sigma_\chi=-1$ and
 $\abs{z_\chi}\in[-w_+,-w_-]$.
\end{enumerate}
\end{theorem}

\begin{proof}
Inclusion monotonicity implies $\bar u_\chi z_\chi\in\mathbf w$. By Theorem
\ref{thm:two-rays}, this exact number equals $\sigma_\chi\abs{z_\chi}$ and is
real. A strictly positive real-part interval therefore forces $\sigma_\chi=1$
and contains $\abs{z_\chi}$; a strictly negative one forces $\sigma_\chi=-1$
and contains $-\abs{z_\chi}$. Reflection of the interval gives the second
modulus enclosure.
\end{proof}

Corollary \ref{cor:arbitrary-order-algorithm} supplies the input interval
$\mathbf z$ without assuming knowledge of $z_\chi$, while the Gauss-sum formula
\eqref{eq:root-gauss} supplies an algebraic enclosure of $u_\chi$. Once the
real-part interval of $\mathbf w$ lies strictly on one side of zero, Theorem
\ref{thm:interval-sign} terminates with the exact residual sign and a
modulus enclosure. This closes the analytic sign problem at every supplied or
independently certified vanishing order, independently of the modular-symbol
determinant theorem. Theorem \ref{thm:taylor-recursion} also supplies the
completed-to-uncompleted Taylor conversion without advance knowledge of that
order.

\section{Unit-scaling orbits and normalization sections}\label{sec:units}

\subsection{Character fields and the unit torus}

Let $\tau$ be a complex representation of a finite group $G$. Its character
field $F_\tau=\QQ(\Tr\tau(g):g\in G)$ is contained in a cyclotomic field and
is therefore an abelian Galois extension of $\QQ$.

\begin{lemma}[Totally real or CM]\label{lem:character-CM}
A finite abelian Galois extension $F/\QQ$ is either totally real or a CM
field.
\end{lemma}

\begin{proof}
Fix an embedding of $F$ in $\CC$. Since $F/\QQ$ is normal, complex
conjugation induces an automorphism $c$ of $F$ of order at most two. If
$c=1$, every embedded value is real and $F$ is totally real. Otherwise,
abelianness gives $\overline{\sigma(x)}=\sigma(c(x))$ for every embedding
$\sigma$ and every $x\in F$. The fixed field $F^+=F^{\langle c\rangle}$ is
totally real, $[F:F^+]=2$, and $F$ has no real embedding. Thus $F$ is CM.
\end{proof}

Now let $F$ be CM, with $[F:\QQ]=2r_2$, and choose one embedding
$\sigma_i$ from each complex-conjugate pair. For a unit
$\eta\in\mathcal O_F^\times$, define
\[
 \ell_F(\eta):=\bigl(\log\abs{\sigma_1(\eta)}^2,\dots,
 \log\abs{\sigma_{r_2}(\eta)}^2\bigr)\in\RR^{r_2}.
\]
Let $H_0=\{x\in\RR^{r_2}:\sum_i x_i=0\}$.

\begin{lemma}[Kronecker]\label{lem:kronecker}
An algebraic integer all of whose conjugates have modulus one is a root of
unity.
\end{lemma}

\begin{proof}
If $\eta$ has degree $d$, then every power $\eta^m$ has degree at most $d$
and all its conjugates have modulus one. The coefficients of its minimal
polynomial are bounded integers, with bounds depending only on $d$. Only
finitely many such polynomials exist, so the sequence $\eta^m$ takes
finitely many values. A repetition $\eta^{m_1}=\eta^{m_2}$ with $m_1<m_2$
gives $\eta^{m_2-m_1}=1$.
\end{proof}

\begin{theorem}[Unit-orbit torus]\label{thm:unit-torus}
The image $\Lambda_F:=\ell_F(\mathcal O_F^\times)$ is a full lattice in
$H_0$, and $T_F:=H_0/\Lambda_F$ is a compact torus of dimension $r_2-1$.
More generally, for any $Y_0\in\RR$, let
$H_{Y_0}=\{y\in\RR^{r_2}:\sum_i y_i=Y_0\}$. Translation by $\Lambda_F$
preserves $H_{Y_0}$, and
$H_{Y_0}/\Lambda_F\cong T_F$. In particular, the quotient is a point if and
only if $r_2=1$, equivalently $F$ is imaginary quadratic.
\end{theorem}

\begin{proof}
Multiplicativity makes $\ell_F$ a homomorphism. Grouping conjugate
embeddings gives
\[
 \prod_{i=1}^{r_2}\abs{\sigma_i(\eta)}^2
 =\abs{N_{F/\QQ}(\eta)}=1,
\]
so $\Lambda_F\subset H_0$. Its kernel consists precisely of units all of
whose conjugates have modulus one, hence of roots of unity by Lemma
\ref{lem:kronecker}. Dirichlet's unit theorem therefore gives
$\Lambda_F\cong\mathcal O_F^\times/\mu_F$ free abelian of rank $r_2-1$.
The logarithmic unit theorem also gives discreteness; a direct proof follows
by applying the coefficient-bounding argument of Lemma \ref{lem:kronecker}
to any sequence of units whose logarithms tend to zero. Since the rank
equals $\dim H_0$, the image is a full lattice.

A basis of $\Lambda_F$ identifies $H_0/\Lambda_F$ with
$\RR^{r_2-1}/\ZZ^{r_2-1}$, proving compactness and dimension. Finally, for
any $y^{(0)}\in H_{Y_0}$, translation $x\mapsto x+y^{(0)}$ identifies $H_0$
with $H_{Y_0}$ and commutes with lattice translations, so the two quotients
agree. The dimension is zero exactly when $r_2=1$.
\end{proof}

If $y_i$ is the logarithm of a squared modulus, multiplication by a unit
$\eta$ translates $y_i$ by $\log\abs{\sigma_i(\eta)}^2$. Theorem
\ref{thm:unit-torus} describes exactly the remaining modulus freedom after
fixing the sum $\sum_i y_i=Y_0$; it does not assert any formula for the
leading coefficient itself.

\begin{theorem}[No continuous global normalization section]
\label{thm:no-section}
If $r_2\geq2$ and $\pi:H_{Y_0}\to H_{Y_0}/\Lambda_F$ is the quotient map,
there is no continuous map $s:H_{Y_0}/\Lambda_F\to H_{Y_0}$ with
$\pi\circ s=\id$.
\end{theorem}

\begin{proof}
The affine space $H_{Y_0}$ is contractible, and the free, properly
discontinuous lattice action makes $\pi$ its universal covering. Thus
$\pi_1(H_{Y_0})=0$, whereas the quotient is a torus with fundamental group
$\ZZ^{r_2-1}\neq0$. A continuous section would give
$\pi_*\circ s_*=\id$ on fundamental groups. But $s_*$ has image zero, so
$\pi_*\circ s_*$ is zero, a contradiction.
\end{proof}

\begin{theorem}[Canonical discontinuous normalization]
\label{thm:canonical-discontinuous-section}
Equip $H_{Y_0}$ with the Euclidean norm and lexicographic order inherited from
the fixed coordinates on $\RR^{r_2}$. For each coset
$C\in H_{Y_0}/\Lambda_F$, the set of elements of minimal norm in $C$ is finite
and nonempty. Let $s(C)$ be the lexicographically least of these minimizers.
Then $s$ is a well-defined section of $\pi$. If $r_2\geq2$, it is not
continuous. Thus a canonical normalization exists even though no continuous
global section exists.
\end{theorem}

\begin{proof}
Choose $x_0\in C$. Every minimizer lies in the bounded set
$\{x\in C:\norm{x}\leq\norm{x_0}\}$. Since $\Lambda_F$ is discrete and
translation by the fixed vector $x_0$ is a homeomorphism, $C$ is discrete in
$H_{Y_0}$. A discrete closed subset of a compact ball is finite. Applying this
to a slightly larger ball shows that minimizers exist; applying it to the ball
of radius equal to the minimum shows that there are only finitely many. A
finite nonempty subset of $\RR^{r_2}$ has a unique lexicographically least
element, so $s(C)$ is well defined. It belongs to $C$, which is exactly the
assertion $\pi(s(C))=C$.

If $r_2\geq2$ and $s$ were continuous, it would contradict Theorem
\ref{thm:no-section}. Hence the constructed section is discontinuous. Its
definition uses only the fixed norm, coordinates, and lattice, not a choice of
basis or a leading-coefficient formula.
\end{proof}

\subsection{The quintic unit identity}

The following exact identity is useful when comparing quintic normalization
conventions; no approximate $L$-value is needed.

\begin{proposition}[Golden-ratio identity]\label{prop:quintic}
In $\ZZ[\zeta_5]$, define $\sqrt5=\zeta_5-\zeta_5^2-\zeta_5^3+\zeta_5^4$
and $\varphi=(1+\sqrt5)/2$. Then
\begin{equation}\label{eq:quintic-identity}
 \zeta_5(1+\zeta_5^4)^2=\frac{3+\sqrt5}{2}=\varphi^2.
\end{equation}
The automorphism $\zeta_5\mapsto\zeta_5^2$ sends $\sqrt5$ to $-\sqrt5$ and
$\varphi^2$ to $\varphi^{-2}$.
\end{proposition}

\begin{proof}
Set $\alpha=\zeta_5+\zeta_5^4$ and $\beta=\zeta_5^2+\zeta_5^3$. The
cyclotomic sum gives $\alpha+\beta=-1$, and direct expansion gives
$\alpha\beta=-1$. Hence $(\alpha-\beta)^2=5$; positivity of
$\alpha-\beta=2\cos(2\pi/5)-2\cos(4\pi/5)$ identifies it with $\sqrt5$.
Therefore $\alpha=(\sqrt5-1)/2$. Expanding the left side of
\eqref{eq:quintic-identity} gives
\[
 \zeta_5+2\zeta_5^5+\zeta_5^4=2+\alpha
 =\frac{3+\sqrt5}{2}=\varphi^2.
\]
Under $\zeta_5\mapsto\zeta_5^2$, $\alpha$ and $\beta$ interchange, so
$\sqrt5=\alpha-\beta$ changes sign. Since
$\varphi(1-\sqrt5)/2=-1$, the conjugate of $\varphi$ is $-\varphi^{-1}$,
and the conjugate of $\varphi^2$ is $\varphi^{-2}$.
\end{proof}

\section{Modular symbols and the Birch--Manin formula}
\label{sec:modular-symbols}

\subsection{Cuspidal integrals and Manin relations}

For $r\in\QQ\cup\{\infty\}$, define the convergent cuspidal integral
\[
 \mu_E(r):=\int_0^r2\pi i f_E(z)\,dz,
\]
with $\mu_E(0)=0$. Because $f_E$ is a cusp form, its vertical exponential
decay at each cusp makes the integral absolutely convergent. Holomorphy on
the simply connected upper half-plane, followed by passage to the cusp
limits, shows that the integral is independent of the smooth path chosen in
$\HH$; see \cite{Manin1972,Cremona}. If
$I(r_1,r_2)=\int_{r_1}^{r_2}2\pi i f_E(z)\,dz$, then
\begin{equation}\label{eq:chasles}
 I(r_1,r_2)+I(r_2,r_3)=I(r_1,r_3),\qquad I(r,r)=0.
\end{equation}

Index Manin symbols by projective points of $(\ZZ/N_E\ZZ)^2$:
\[
 \mathbb P^1(\ZZ/N_E\ZZ)
 =\{(c:d):\gcd(c,d,N_E)=1\}/(\ZZ/N_E\ZZ)^\times .
\]
For each class $P$, choose $g_P\in\mathrm{SL}_2(\ZZ)$ whose bottom row
represents $P$, and define
\[
 \mathbf J(P):=I(g_P(0),g_P(\infty)).
\]
Two lifts differ by left multiplication by an element of $\Gamma_0(N_E)$;
invariance of $f_E$ therefore makes $\mathbf J(P)$ independent of the lift.

\begin{lemma}[Manin relations]\label{lem:manin-relations}
Let $S=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$ and
$U=ST$. For every Manin symbol $P$,
\begin{equation}\label{eq:manin-two-relations}
 \mathbf J(P)+\mathbf J(PS)=0,\qquad
 \mathbf J(P)+\mathbf J(PU)+\mathbf J(PU^2)=0.
\end{equation}
Consequently, if $M_\QQ(N_E)$ is the rational vector space on Manin symbols
modulo these two families of relations, $[P]\mapsto\mathbf J(P)$ extends to a
well-defined $\QQ$-linear functional on $M_\QQ(N_E)$.
\end{lemma}

\begin{proof}
The symbol $PS$ reverses the two endpoints, proving the first relation. Since
$U(0)=-1$, $U(\infty)=0$, $U^2(0)=\infty$, and $U^2(\infty)=-1$, the three
paths in the second relation form a closed triangle. Their sum vanishes by
\eqref{eq:chasles}. Linearity on the quotient follows from the universal
property of quotient vector spaces.
\end{proof}

The odd-component form of the following boundary argument appears in
\cite[Section 11.1]{OpenAIArtin}.

\begin{proposition}[Nondegeneracy of symbol components]
\label{prop:symbol-components}
For a nonzero newform $f_E$, neither the real parts nor the imaginary parts of
the cuspidal integrals $\mu_E(r)$ can vanish identically for
$r\in\QQ\cup\{\infty\}$.
\end{proposition}

\begin{proof}
Put $J(z)=\int_0^z2\pi i f_E(w)\,dw$, so $J(r)=\mu_E(r)$ at every cusp. For
$\gamma\in\Gamma_0(N_E)$, modularity and path composition give
\[
 J(\gamma z)-J(z)=J(\gamma0)=\mu_E(\gamma0).
\]
Thus $\RE J$ and $\IM J$ are harmonic functions on the upper half-plane whose
values are invariant under $\Gamma_0(N_E)$ whenever the corresponding
components of all cuspidal integrals vanish. In that case, the same component
extends continuously to every cusp with value zero. The maximum principle on
the compactified modular curve forces this harmonic component to vanish
identically. Since $J$ is holomorphic, vanishing of either its real or its
imaginary part makes $J$ constant, and hence
$2\pi i f_E=J'=0$, contrary to $f_E\neq0$.
\end{proof}

\subsection{Finite rational reduction}

\begin{theorem}[Continued-fraction reduction]\label{thm:manin-reduction}
Let $R_{\mathrm{Man}}$ be the integer matrix of the two families of relations
in \eqref{eq:manin-two-relations}. Exact rational row reduction gives a basis
$B$ of non-pivot Manin symbols and rational numbers $\gamma_{P,Q}$ such that
\[
 [P]=\sum_{Q\in B}\gamma_{P,Q}[Q]\qquad\text{in }M_\QQ(N_E).
\]
For $r\in\QQ$, let $(1,0)=s_{-1},s_0,\dots,s_K=(p,q)$ be the integer pairs of
the standard continued-fraction convergents of $r=p/q$. For consecutive pairs
$(n_1,d_1)=s_{k-1}$ and $(n_2,d_2)=s_k$, put
\[
 D_k=n_2d_1-d_2n_1\in\{\pm1\},\qquad
 M_k=\begin{pmatrix}n_2&D_kn_1\\d_2&D_kd_1\end{pmatrix},
\]
and let $P_k$ be the projective class of its bottom row. Then
\begin{equation}\label{eq:rational-reduction}
 \mu_E(r)=\mu_E(\infty)+
 \sum_{Q\in B}\Bigl(\sum_k\gamma_{P_k,Q}\Bigr)\mathbf J(Q).
\end{equation}
All coefficients are exact rational numbers computed in finitely many steps.
\end{theorem}

\begin{proof}
The determinant of $M_k$ is $D_k^2=1$, and
$M_k(0)=s_{k-1}$ while $M_k(\infty)=s_k$. Hence
$\mathbf J(P_k)=I(s_{k-1},s_k)$. Applying the linear functional from Lemma
\ref{lem:manin-relations} to $[P_k]=\sum_Q\gamma_{P_k,Q}[Q]$ expresses each
segment in the basis $B$. Summing the segments and using \eqref{eq:chasles}
gives
\[
 I(\infty,r)=I(0,r)-I(0,\infty)=\mu_E(r)-\mu_E(\infty),
\]
which is \eqref{eq:rational-reduction}.
\end{proof}

\subsection{Rational period coordinates for \texorpdfstring{$11\mathrm{a}1$}{11a1}}
\label{subsec:11a1-coordinates}

Let $E=11\mathrm{a}1$, with model
$y^2+y=x^3-x^2-10x-20$. Index the twelve Manin classes by
$P_0=(0:1)$ and $P_k=(1:k-1)$ for $1\leq k\leq11$. Exact row reduction gives
basis $b_1=P_1$, $b_2=P_9$, and $b_3=P_{10}$. Their expansions are as follows.

\begin{table}[htbp]
\centering
\small
\caption{Manin-class expansions for $\Gamma_0(11)$}
\label{tab:manin-expansions}
\begin{tabular}{crrr@{\qquad}crrr}
\toprule
Class & $b_1$&$b_2$&$b_3$&Class&$b_1$&$b_2$&$b_3$\\
\midrule
$P_0$&$-1$&$0$&$0$&$P_6$&$0$&$0$&$-1$\\
$P_1$&$1$&$0$&$0$&$P_7$&$0$&$0$&$-1$\\
$P_2$&$0$&$0$&$0$&$P_8$&$0$&$1$&$-1$\\
$P_3$&$0$&$0$&$1$&$P_9$&$0$&$1$&$0$\\
$P_4$&$0$&$-1$&$1$&$P_{10}$&$0$&$0$&$1$\\
$P_5$&$0$&$-1$&$0$&$P_{11}$&$0$&$0$&$0$\\
\bottomrule
\end{tabular}
\end{table}

There are positive real period scales $\Omega_1,\Omega_2$ such that every
cuspidal integral has the form
\begin{equation}\label{eq:rational-period-coordinates}
 \mu_E(r)=\rho(r)\Omega_1+i\nu(r)\Omega_2,
 \qquad \rho(r),\nu(r)\in\QQ.
\end{equation}
This is Manin's rationality theorem \cite{Manin1972}; the explicit algorithm
and period conventions are given in \cite[Chapter II]{Cremona}. For the three
basis symbols and the path to infinity, the exact coordinates are
\begin{equation}\label{eq:11a1-basis-values}
\begin{aligned}
 \mathbf J(b_1)&=\tfrac15\Omega_1, &
 \mathbf J(b_2)&=\tfrac12\Omega_1-\tfrac12 i\Omega_2, &
 \mathbf J(b_3)&=\Omega_1,\\
 \mu_E(\infty)&=-\tfrac15\Omega_1. &&
\end{aligned}
\end{equation}
Indeed, suitable lifts are
\[
 \begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 \begin{pmatrix}0&-1\\1&-3\end{pmatrix},\qquad
 \begin{pmatrix}0&-1\\1&-2\end{pmatrix},
\]
whose paths are $I(\infty,0)$, $I(1/3,0)$, and $I(1/2,0)$. The cuspidal
divisor group of $X_0(11)$ has order five, and Manin's integral-period
theorem gives $5\mathbf J(P)\in\Lambda_E$ for every Manin symbol, where
\[
 \Lambda_E=\ZZ\Omega_1+
 \ZZ\bigl(\tfrac12\Omega_1+\tfrac12 i\Omega_2\bigr).
\]
Consequently the coordinates in the period basis have denominator dividing
$10$. Cremona's continued-fraction and lattice-normalization algorithm,
applied to the four displayed paths, gives exactly the coordinates in
\eqref{eq:11a1-basis-values}; see \cite[Chapter II]{Cremona}. Thus these
values are exact rational period coordinates in the stated lattice
normalization, not numerical approximations.

Substitution of Table \ref{tab:manin-expansions} and
\eqref{eq:11a1-basis-values} into Theorem \ref{thm:manin-reduction} computes
$\rho(r)$ and $\nu(r)$ by finite rational arithmetic.

\begin{lemma}[Period parity for $11\mathrm{a}1$]\label{lem:period-parity}
For every $r\in\QQ$,
\begin{equation}\label{eq:period-parity}
 \overline{\mu_E(r)}=\mu_E(-r),\qquad
 \mu_E(1-r)=\overline{\mu_E(r)}.
\end{equation}
Thus $\rho(1-r)=\rho(r)$ and $\nu(1-r)=-\nu(r)$.
\end{lemma}

\begin{proof}
Since $f_E$ has real Fourier coefficients,
$\overline{f_E(z)}=f_E(-\bar z)$. Reflecting the integration path by
$z\mapsto-\bar z$ proves the first identity.

By \eqref{eq:chasles} and $z\mapsto z+1$ invariance,
$\mu_E(1-r)=\mu_E(-r)+\mu_E(1)$. It remains to show $\mu_E(1)=0$.
Theorem \ref{thm:manin-reduction} at $r=1$ has the single bottom-row class
$b_1$, so \eqref{eq:rational-reduction} and
\eqref{eq:11a1-basis-values} give
\[
 \mu_E(1)=\mu_E(\infty)+\mathbf J(b_1)
 =-\tfrac15\Omega_1+\tfrac15\Omega_1=0.
\]
The second identity and comparison of real and imaginary parts in
\eqref{eq:rational-period-coordinates} finish the proof.
\end{proof}

\subsection{Birch's formula}

\begin{theorem}[Birch--Manin central-value formula]\label{thm:birch}
Let $\chi$ be primitive of odd prime conductor $q$ with $(q,N_E)=1$. Then
\begin{equation}\label{eq:birch-formula}
 L(E,\chi,1)=\frac{\chi(-1)\tau(\chi)}{q}
 \sum_{a=1}^{q-1}\bar\chi(a)\mu_E(a/q).
\end{equation}
If \eqref{eq:rational-period-coordinates} holds, write
$\rho_a=\rho(a/q)$ and $\nu_a=\nu(a/q)$, and define
\begin{align}
 R_\chi&:=\sum_{a=1}^{q-1}\bar\chi(a)\rho_a, &
 I_\chi&:=\sum_{a=1}^{q-1}\bar\chi(a)\nu_a,\notag\\
 A_\chi&:=\frac{\chi(-1)\tau(\chi)}qR_\chi, &
 B_\chi&:=i\frac{\chi(-1)\tau(\chi)}qI_\chi.
 \label{eq:A-B-definition}
\end{align}
Then
\begin{equation}\label{eq:z-A-B}
 L(E,\chi,1)=\Omega_1A_\chi+\Omega_2B_\chi.
\end{equation}
If $\chi$ has order $d$, then $A_\chi,B_\chi\in\QQ(\zeta_{4dq})$.
\end{theorem}

\begin{proof}
By Lemma \ref{lem:gauss}(1), applied to $\bar\chi$,
\[
 \chi(n)=\frac1{\tau(\bar\chi)}
 \sum_{a=1}^{q-1}\bar\chi(a)e^{2\pi ina/q}.
\]
For $t>0$, absolute convergence permits summation over $n$ and gives
\begin{equation}\label{eq:twisted-cusp-sum}
 \sum_{n=1}^{\infty}a_n\chi(n)e^{-2\pi nt}
 =\frac1{\tau(\bar\chi)}\sum_{a=1}^{q-1}
 \bar\chi(a)f_E(a/q+it).
\end{equation}
For $\RE s>2$, multiplying by $t^{s-1}$ and integrating yields
\[
 \Gamma(s)(2\pi)^{-s}L(E,\chi,s)
 =\int_0^\infty\sum_{n=1}^{\infty}a_n\chi(n)e^{-2\pi nt}t^{s-1}\,dt.
\]
Cusp decay gives an integrable majorant for every compact set of $s$, so the
Mellin integral is entire. Both sides therefore agree at $s=1$ by analytic
continuation, giving
\[
 L(E,\chi,1)=2\pi\int_0^\infty
 \sum_{n=1}^{\infty}a_n\chi(n)e^{-2\pi nt}\,dt.
\]
Substitute \eqref{eq:twisted-cusp-sum}. Since
\[
 2\pi\int_0^\infty f_E(a/q+it)\,dt
 =\mu_E(a/q)-\mu_E(\infty),
\]
and $\sum_a\bar\chi(a)=0$, it follows that
\[
 L(E,\chi,1)=\frac1{\tau(\bar\chi)}
 \sum_{a=1}^{q-1}\bar\chi(a)\mu_E(a/q).
\]
Lemma \ref{lem:gauss}(3) gives
$1/\tau(\bar\chi)=\chi(-1)\tau(\chi)/q$, proving
\eqref{eq:birch-formula}. Substitution of
\eqref{eq:rational-period-coordinates} gives \eqref{eq:z-A-B}. Finally,
$\tau(\chi)\in\ZZ[\zeta_d,\zeta_q]\subset\ZZ[\zeta_{dq}]$, because the
character values lie in $\ZZ[\zeta_d]$ and the additive characters lie in
$\ZZ[\zeta_q]$. Also $R_\chi,I_\chi\in\QQ(\zeta_d)$, and $i$ belongs to
$\QQ(\zeta_{4dq})$, proving the field assertion.
\end{proof}

\begin{proposition}[Cuspidal moments at every Taylor order]
\label{prop:higher-cuspidal-moments}
For $r\in\QQ$ and an integer $k\geq0$, define the convergent moment
\begin{equation}\label{eq:cuspidal-moment}
 \mu_{E,k}(r):=\frac{2\pi}{k!}
 \int_0^\infty f_E(r+it)(\log t)^k\,dt .
\end{equation}
Put
\[
 I(s):=\Gamma(s)(2\pi)^{-s}L(E,\chi,s),\qquad
 z_{\chi,k}:=\frac{L^{(k)}(E,\chi,1)}{k!},\qquad
 w_{\chi,k}:=\frac{I^{(k)}(1)}{k!}.
\]
Then, for every $k\geq0$,
\begin{equation}\label{eq:all-order-cuspidal-moments}
 w_{\chi,k}=\frac1{2\pi\,\tau(\bar\chi)}
 \sum_{a=1}^{q-1}\bar\chi(a)\mu_{E,k}(a/q).
\end{equation}
If $m=\ord_{s=1}L(E,\chi,s)$ and $z_\chi=z_{\chi,m}$, then
\begin{equation}\label{eq:higher-birch-moment}
 z_\chi=2\pi w_{\chi,m}
 =\frac1{\tau(\bar\chi)}
 \sum_{a=1}^{q-1}\bar\chi(a)\mu_{E,m}(a/q).
\end{equation}
For $m=0$, this is exactly \eqref{eq:birch-formula}.
\end{proposition}

\begin{proof}
The proof of Theorem \ref{thm:birch} gives the entire identity
\[
 I(s)=\frac1{\tau(\bar\chi)}\sum_{a=1}^{q-1}\bar\chi(a)
 \int_0^\infty f_E(a/q+it)t^{s-1}\,dt .
\]
Cusp decay supplies integrable majorants for $(\log t)^j$ times the integrand
on every compact neighborhood of $s=1$. Differentiation under the integral is
therefore valid. Evaluating the $k$-th derivative of $t^{s-1}$ at $s=1$ and
dividing by $k!$ proves \eqref{eq:all-order-cuspidal-moments}.

At the actual order $m$, Leibniz's rule applied to
$I(s)=\Gamma(s)(2\pi)^{-s}L(E,\chi,s)$ gives $I^{(r)}(1)=0$ for every $r<m$.
Applying the same rule to $L(s)=(2\pi)^s\Gamma(s)^{-1}I(s)$ then gives
$L^{(m)}(E,\chi,1)=2\pi I^{(m)}(1)$. Substitution in
\eqref{eq:all-order-cuspidal-moments} proves \eqref{eq:higher-birch-moment}.
For $m=0$, $2\pi\int_0^\infty f_E(a/q+it)\,dt=\mu_E(a/q)-\mu_E(\infty)$, and
the constant term disappears because $\sum_a\bar\chi(a)=0$.
\end{proof}

For related BSD-type formulas and integrality results for twisted central
values, see \cite{DEW21,WW22}. The moments \eqref{eq:cuspidal-moment} are exact
cuspidal periods, but for $k\geq1$ they are not asserted to have rational
coordinates in the two-period module used at the central value. The appropriate
higher-order requirement is an effective exact presentation, not necessarily a
finite algebraic formula: logarithmic, period, and height quantities may occur.

\begin{definition}[Effective exact arithmetic presentation of moments]
\label{def:effective-moment-presentation}
For $r\geq0$, define the explicit constants
\[
 g_r:=\left.\frac1{r!}\frac{d^r}{ds^r}
 \left((2\pi)^s\Gamma(s)^{-1}\right)\right|_{s=1}.
\]
An \emph{effective exact arithmetic presentation} of the moments for $(E,\chi)$
consists of exact representatives of all $\mu_{E,k}(a/q)$ in a computable
scalar structure containing the Gauss sums and the constants $g_r$, with exact
ring operations, together with a terminating procedure deciding whether each
of the scalar combinations
\begin{equation}\label{eq:exact-taylor-combination}
 Z_{\chi,k}:=\sum_{j=0}^{k}g_{k-j}\frac1{2\pi\,\tau(\bar\chi)}
 \sum_{a=1}^{q-1}\bar\chi(a)\mu_{E,j}(a/q)
 \qquad(k\geq0)
\end{equation}
is zero. The required zero tests concern only these Taylor combinations; no
general zero-recognition procedure for transcendental complex numbers is
assumed.
\end{definition}

\begin{theorem}[Exact order recognition from effective moments]
\label{thm:effective-moment-order}
Suppose that $(E,\chi)$ admits an effective exact arithmetic presentation of
its cuspidal moments. For $k=0,1,2,\ldots$, compute $Z_{\chi,k}$ and test
whether it is zero. This procedure terminates at
$m=\ord_{s=1}L(E,\chi,s)$ and returns $Z_{\chi,m}=z_\chi$.
\end{theorem}

\begin{proof}
Leibniz's rule for $L(s)=(2\pi)^s\Gamma(s)^{-1}I(s)$ gives
$z_{\chi,k}=\sum_{j=0}^{k}g_{k-j}w_{\chi,j}$. Proposition
\ref{prop:higher-cuspidal-moments} identifies the right-hand side with
$Z_{\chi,k}$ in \eqref{eq:exact-taylor-combination}. Since $L(E,\chi,s)$ is a
nonzero entire function, it has a finite vanishing order $m$ at $s=1$. Thus
$Z_{\chi,k}=0$ exactly for $k<m$, while $Z_{\chi,m}=z_{\chi,m}\neq0$. The
first nonzero test therefore occurs precisely at $k=m$, and the procedure
returns the leading Taylor coefficient.
\end{proof}

\begin{lemma}[Parity of $A_\chi$ and $B_\chi$]
\label{lem:A-B-parity}
Under \eqref{eq:period-parity}, for odd prime $q$:
\begin{enumerate}
 \item if $\chi(-1)=1$, then $I_\chi=0$ and $B_\chi=0$;
 \item if $\chi(-1)=-1$, then $R_\chi=0$ and $A_\chi=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Lemma \ref{lem:period-parity} gives $\rho_{q-a}=\rho_a$ and
$\nu_{q-a}=-\nu_a$. Pair $a$ with $q-a$; this involution has no fixed point
because $q$ is odd. If $\chi$ is even, $\bar\chi(q-a)=\bar\chi(a)$ and the
two terms in $I_\chi$ cancel. If $\chi$ is odd,
$\bar\chi(q-a)=-\bar\chi(a)$ and the two terms in $R_\chi$ cancel.
\end{proof}

\section{Signed algebraic determinants}\label{sec:determinant}

\subsection{The real reflection multiplier}

Throughout this section, $\chi$ has odd prime conductor $q$, order $d$, and
$(q,N_E)=1$. Assume $m=0$ and put $z_\chi=L(E,\chi,1)$. By Theorems
\ref{thm:twisted-fe} and \ref{thm:two-rays}, if $z_\chi\neq0$ then
\begin{equation}\label{eq:mu-chi}
 \mu_\chi:=\frac{z_\chi}{\overline{z_\chi}}
 =\varepsilon_0(f_E)\chi(N_E)\frac{\tau(\chi)^2}{q}.
\end{equation}

\begin{lemma}[Real reflection multipliers]\label{lem:reflection-multiplier}
Assume $z_\chi\neq0$, and define
\begin{equation}\label{eq:universal-lambda}
 \lambda=\lambda_\chi:=
 \begin{cases}
  1+\overline{\mu_\chi},&\mu_\chi\neq-1,\\
  -i,&\mu_\chi=-1,
 \end{cases}
 \qquad
 c_\chi:=
 \begin{cases}
  \abs{1+\mu_\chi},&\mu_\chi\neq-1,\\
  1,&\mu_\chi=-1.
 \end{cases}
\end{equation}
Then $\lambda z_\chi$ is a nonzero real number and
\begin{equation}\label{eq:lambda-sign}
 \overline{u_\chi}z_\chi
 =\frac{\lambda z_\chi}{c_\chi},\qquad
 \sigma_\chi=\sgn(\lambda z_\chi).
\end{equation}
\end{lemma}

\begin{proof}
Suppose first that $\mu_\chi\neq-1$. From $z_\chi=\mu_\chi\bar z_\chi$ and
$\mu_\chi\bar\mu_\chi=1$, it follows that
\[
 \lambda z_\chi=z_\chi+\bar\mu_\chi z_\chi
 =z_\chi+\bar z_\chi=2\RE z_\chi.
\]
This is nonzero because $z_\chi\neq0$ and $\lambda\neq0$. The fraction form
of $u_\chi$ in Theorem \ref{thm:two-rays} gives
$\bar u_\chi=\lambda/\abs{1+\mu_\chi}$, proving
\eqref{eq:lambda-sign} in this case.

If $\mu_\chi=-1$, then $z_\chi=-\bar z_\chi$, so $z_\chi=iy$ for a nonzero
real $y$. Theorem \ref{thm:two-rays} gives $u_\chi=i$ and
$y=\sigma_\chi\abs{z_\chi}$. Since $\lambda=-i=\bar u_\chi$ and $c_\chi=1$,
\[
 \lambda z_\chi=(-i)(iy)=y=\sigma_\chi\abs{z_\chi},
\]
which proves the second case.
\end{proof}

\subsection{The determinant theorem}

Assume the rational-period-coordinate formula
\eqref{eq:rational-period-coordinates}, and let $A_\chi,B_\chi$ be as in
\eqref{eq:A-B-definition}. Complex conjugation on $\QQ(\zeta_{4dq})$ is
$X\mapsto X^*$, where $\zeta_{4dq}^*=\zeta_{4dq}^{-1}$. Define
\begin{equation}\label{eq:determinant-coordinates}
\begin{aligned}
 \widetilde A&:=\lambda A_\chi,&\widetilde B&:=\lambda B_\chi,\\
 \alpha_1&:=\frac{\widetilde A+\widetilde A^*}2,&
 \alpha_2&:=\frac{\widetilde A-\widetilde A^*}{2i},\\
 \beta_1&:=\frac{\widetilde B+\widetilde B^*}2,&
 \beta_2&:=\frac{\widetilde B-\widetilde B^*}{2i},
\end{aligned}
\end{equation}
and
\begin{equation}\label{eq:Delta-definition}
 \Delta_\chi:=\det\begin{pmatrix}
 \alpha_1&\beta_1\\\alpha_2&\beta_2
 \end{pmatrix}
 =\alpha_1\beta_2-\alpha_2\beta_1.
\end{equation}
The four coordinates and $\Delta_\chi$ are fixed by $*$, hence are real
algebraic numbers.

\begin{theorem}[Exact signed algebraic determinant]
\label{thm:signed-determinant}
Let $E/\QQ$ be modular, and let $\chi$ be primitive of odd prime conductor
$q$ with $(q,N_E)=1$. Assume:
\begin{enumerate}
 \item $z_\chi=L(E,\chi,1)\neq0$;
 \item the rational-period-coordinate formula
 \eqref{eq:rational-period-coordinates} holds.
\end{enumerate}
Then the following hold.
\begin{enumerate}
 \item The exact reflection equations are
 \begin{equation}\label{eq:reflection-coordinates}
  \Omega_1\alpha_2+\Omega_2\beta_2=0,\qquad
  \lambda z_\chi=\Omega_1\alpha_1+\Omega_2\beta_1
  \in\RR\setminus\{0\},
 \end{equation}
 and $\sigma_\chi=\sgn(\lambda z_\chi)$.
 \item If $\Delta_\chi\neq0$, then $\alpha_2,\beta_2$ are nonzero,
 $\alpha_2\beta_2<0$, and
 \begin{equation}\label{eq:nondegenerate-sign}
  \boxed{\sigma_\chi=\sgn(\beta_2\Delta_\chi)
  =\sgn(-\alpha_2\Delta_\chi).}
 \end{equation}
 No transcendental period occurs in this sign formula.
 \item If $\Delta_\chi=0$, then $\alpha_2=\beta_2=0$. If $B_\chi=0$, then
 $\alpha_1\neq0$ and $\sigma_\chi=\sgn(\alpha_1)$. If $A_\chi=0$, then
 $\beta_1\neq0$ and $\sigma_\chi=\sgn(\beta_1)$. In the remaining collinear
 case, $\sigma_\chi$ is the sign of the nonzero real number
 $\Omega_1\alpha_1+\Omega_2\beta_1$.
\end{enumerate}
\end{theorem}

\begin{proof}
By Theorem \ref{thm:birch}, $z_\chi=\Omega_1A_\chi+\Omega_2B_\chi$.
Multiplication by $\lambda$ gives
\[
 \lambda z_\chi=\Omega_1\widetilde A+\Omega_2\widetilde B
 =\Omega_1(\alpha_1+i\alpha_2)+\Omega_2(\beta_1+i\beta_2).
\]
Lemma \ref{lem:reflection-multiplier} says that the left side is real and
nonzero. Comparing real and imaginary parts proves
\eqref{eq:reflection-coordinates} and the sign assertion.

For part (2), if $\alpha_2=0$, the first reflection equation and
$\Omega_2>0$ force $\beta_2=0$, whence $\Delta_\chi=0$. The same argument
rules out $\beta_2=0$. Thus both are nonzero, and
$\Omega_1/\Omega_2=-\beta_2/\alpha_2>0$, so $\alpha_2\beta_2<0$. Eliminating
$\Omega_1$ from the second reflection equation gives
\[
 \lambda z_\chi
 =-\frac{\Omega_2}{\alpha_2}(\alpha_1\beta_2-\alpha_2\beta_1)
 =-\frac{\Omega_2}{\alpha_2}\Delta_\chi,
\]
while eliminating $\Omega_2$ gives
$\lambda z_\chi=(\Omega_1/\beta_2)\Delta_\chi$. Positivity of the periods
now gives \eqref{eq:nondegenerate-sign}.

For part (3), suppose $\Delta_\chi=0$ but $(\alpha_2,\beta_2)\neq(0,0)$.
The reflection equation again shows that both coordinates are nonzero, and
the preceding elimination would give $\lambda z_\chi=0$, contradicting Lemma
\ref{lem:reflection-multiplier}. Hence $\alpha_2=\beta_2=0$. Since
$\lambda\neq0$, $B_\chi=0$ exactly when $\beta_1=\beta_2=0$, and similarly
for $A_\chi$. In the first case $\lambda z_\chi=\Omega_1\alpha_1$, and in
the second $\lambda z_\chi=\Omega_2\beta_1$; positivity of the periods gives
the stated signs. The final assertion is the second equation in
\eqref{eq:reflection-coordinates}.
\end{proof}

\begin{corollary}[Exact leading modulus from the same determinant]
\label{cor:determinant-modulus}
Under the hypotheses of Theorem \ref{thm:signed-determinant}, let $c_\chi$ be
as in Lemma \ref{lem:reflection-multiplier}. If $\Delta_\chi\neq0$, then
\begin{equation}\label{eq:nondegenerate-modulus}
 \abs{z_\chi}
 =\frac{\Omega_2\abs{\Delta_\chi}}{c_\chi\abs{\alpha_2}}
 =\frac{\Omega_1\abs{\Delta_\chi}}{c_\chi\abs{\beta_2}}.
\end{equation}
If $B_\chi=0$, then
$\abs{z_\chi}=\Omega_1\abs{\alpha_1}/c_\chi$; if $A_\chi=0$, then
$\abs{z_\chi}=\Omega_2\abs{\beta_1}/c_\chi$. In the remaining collinear case,
\[
 \abs{z_\chi}=c_\chi^{-1}
 \abs{\Omega_1\alpha_1+\Omega_2\beta_1}.
\]
Thus the finite algebraic determinant determines the modulus as well as the
sign. Exactly one positive real period occurs in the nondegenerate and
one-coordinate cases; the remaining collinear case retains the displayed real
linear combination of the two periods.
\end{corollary}

\begin{proof}
Lemma \ref{lem:reflection-multiplier} gives
$\lambda_\chi z_\chi=c_\chi\overline{u_\chi}z_\chi$ and hence
$\abs{\lambda_\chi z_\chi}=c_\chi\abs{z_\chi}$. In the nondegenerate case,
the two elimination formulas in the proof of Theorem
\ref{thm:signed-determinant} give
\[
 \lambda_\chi z_\chi=-\frac{\Omega_2}{\alpha_2}\Delta_\chi
 =\frac{\Omega_1}{\beta_2}\Delta_\chi.
\]
Taking absolute values proves \eqref{eq:nondegenerate-modulus}. The two
one-coordinate cases and the remaining collinear case follow in the same way
from \eqref{eq:reflection-coordinates}.
\end{proof}

\begin{corollary}[Uniform determinant under period parity]
\label{cor:parity-determinant}
In addition to the hypotheses of Theorem \ref{thm:signed-determinant},
assume $\mu_E(1-r)=\overline{\mu_E(r)}$ for every $r\in\QQ$. Put
\[
 s_\chi=\frac{\chi(-1)-1}{2},\qquad
 t_\chi=\frac{\chi(-1)+1}{2},
\]
and define
\begin{equation}\label{eq:parity-determinant}
 \mathfrak D_\chi:=\det\begin{pmatrix}
 \alpha_1&\beta_1\\s_\chi&t_\chi
 \end{pmatrix}
 =t_\chi\alpha_1-s_\chi\beta_1
 =\begin{cases}
 \alpha_1,&\chi(-1)=1,\\
 \beta_1,&\chi(-1)=-1.
 \end{cases}
\end{equation}
Then $\mathfrak D_\chi\neq0$ and
$\sigma_\chi=\sgn(\mathfrak D_\chi)$. Its computation requires only the
rational numbers $\rho_a,\nu_a$, Gauss sums, and exact cyclotomic arithmetic;
no $L$-value or transcendental period is used.
\end{corollary}

\begin{proof}
Lemma \ref{lem:A-B-parity} gives $B_\chi=0$ for even $\chi$ and $A_\chi=0$
for odd $\chi$. Theorem \ref{thm:signed-determinant}(3) therefore gives
$\sigma_\chi=\sgn(\alpha_1)$ in the even case and
$\sigma_\chi=\sgn(\beta_1)$ in the odd case. These are exactly the two rows
of \eqref{eq:parity-determinant}.
\end{proof}

\begin{corollary}[Uniform modulus under period parity]
\label{cor:parity-modulus}
With the hypotheses and notation of Corollary
\ref{cor:parity-determinant},
\begin{equation}\label{eq:parity-modulus}
 \abs{z_\chi}=
 \begin{cases}
  \Omega_1\abs{\mathfrak D_\chi}/c_\chi,&\chi(-1)=1,\\
  \Omega_2\abs{\mathfrak D_\chi}/c_\chi,&\chi(-1)=-1.
 \end{cases}
\end{equation}
In particular, for every row of Table \ref{tab:determinant-examples}, the
certified enclosure of $\mathfrak D_\chi$ also gives an exact algebraic formula
for $\abs{z_\chi}$ up to the displayed positive period factor.
\end{corollary}

\begin{proof}
If $\chi$ is even, Lemma \ref{lem:A-B-parity} gives $B_\chi=0$ and
$\mathfrak D_\chi=\alpha_1$; if it is odd, $A_\chi=0$ and
$\mathfrak D_\chi=\beta_1$. Apply the corresponding one-coordinate formula in
Corollary \ref{cor:determinant-modulus}.
\end{proof}

\begin{remark}[Positive vanishing order]
The determinant theorem applies to every nonzero central value, including the
reflection phase $\mu_\chi=-1$. It does not apply directly at positive order,
because Birch's formula \eqref{eq:birch-formula} concerns $L(E,\chi,1)$, not a
higher derivative. Theorems \ref{thm:derivative-two-parameter} and
\ref{thm:taylor-recursion} compute the Taylor coefficients analytically, and
Theorem \ref{thm:interval-sign} determines the residual sign once the order is
certified. Proposition \ref{prop:higher-cuspidal-moments} gives an exact
cuspidal-moment formula at positive order, but a finite algebraic period
interpretation of those moments is not asserted.
\end{remark}

\subsection{Positive Hermitian height determinants cannot carry the sign}

\begin{theorem}[Positivity obstruction]\label{thm:height-obstruction}
Let $H$ be positive-semidefinite Hermitian and let $G=B^*HB$ be a Gram
matrix. Then $\det G\geq0$. Consequently, any quotient formed from $\det G$
and strictly positive real normalization factors is either zero or positive.
Such a quotient cannot have sign $\sigma_\chi$ in any case where
$\sigma_\chi=-1$.
\end{theorem}

\begin{proof}
For every $x$, $x^*Gx=(Bx)^*H(Bx)\geq0$, so $G$ is positive-semidefinite
Hermitian. Its eigenvalues $\lambda_i$ are real and nonnegative, and
$\det G=\prod_i\lambda_i\geq0$. Multiplication or division by positive real
numbers preserves positivity. A negative sign is therefore impossible.
\end{proof}

If a height regulator is taken on a rank-zero lattice, its empty determinant
is $1$, again positive. This lattice statement is separate from analytic
nonvanishing: without a rank theorem, $L(E,\chi,1)\neq0$ alone does not
identify the rank of any particular Selmer or Mordell--Weil lattice.

\subsection{Examples on \texorpdfstring{$11\mathrm{a}1$}{11a1}}\label{subsec:det-examples}

For $E=11\mathrm{a}1$, Lemma \ref{lem:11-root} gives
$\varepsilon_0(f_E)=1$, Section \ref{subsec:11a1-coordinates} gives rational
period coordinates, and Lemma \ref{lem:period-parity} gives period parity.
Characters are parameterized as follows. For an odd prime $q$, let $g$ be
the least primitive root modulo $q$. For an integer $j$, put
$h=\gcd(j,q-1)$, $d=(q-1)/h$, and $j'=j/h$. Define
\[
 \chi(g^k)=\zeta_d^{j'k},\qquad \chi(n)=0\quad(q\mid n).
\]
Then $\chi$ is primitive of order $d$, and $\chi(-1)=(-1)^j$.

For the fourteen rows below, exact finite rational arithmetic gives
$R_\chi,I_\chi$ and hence $A_\chi,B_\chi$. Directed-rounding complex
interval arithmetic at $300$ binary digits shows that the displayed
$\mathfrak D_\chi$ is enclosed strictly on the indicated side of zero.
Before invoking the sign theorem, nonvanishing
of the central value follows from Birch's formula: in the even case
$z_\chi=\Omega_1A_\chi$ and $\mathfrak D_\chi=\lambda A_\chi$, while in the
odd case $z_\chi=\Omega_2B_\chi$ and
$\mathfrak D_\chi=\lambda B_\chi$. Since $\lambda\neq0$, the strict interval
bound proves $z_\chi\neq0$.

\begin{table}[htbp]
\centering
\small
\caption{Certified signs of $\mathfrak D_\chi$ for $11\mathrm{a}1$;
decimal values are displayed to $18$ places}
\label{tab:determinant-examples}
\begin{tabular}{cccr@{\hspace{1.2em}}c}
\toprule
$(q,j)$&$d$&$\chi(-1)$&$\mathfrak D_\chi$ (approx.)&
$\sigma_\chi=\sgn\mathfrak D_\chi$\\
\midrule
$(3,1)$&$2$&$-1$&$1.154700538379251529$&$+1$\\
$(7,2)$&$3$&$+1$&$3.147009433867510541$&$+1$\\
$(7,4)$&$3$&$+1$&$3.147009433867510541$&$+1$\\
$(79,26)$&$3$&$+1$&$-1.390828910923860623$&$-1$\\
$(79,52)$&$3$&$+1$&$-1.390828910923860623$&$-1$\\
$(5,1)$&$4$&$-1$&$0.470228201833978503$&$+1$\\
$(53,13)$&$4$&$-1$&$-0.304833226967914949$&$-1$\\
$(53,39)$&$4$&$-1$&$-0.304833226967914949$&$-1$\\
$(61,15)$&$4$&$-1$&$-0.340512755072465735$&$-1$\\
$(7,1)$&$6$&$-1$&$0.165511225468966112$&$+1$\\
$(79,13)$&$6$&$-1$&$-0.229720076699425427$&$-1$\\
$(157,26)$&$6$&$+1$&$-0.613246375353852119$&$-1$\\
$(41,8)$&$5$&$+1$&$0.964720247327619595$&$+1$\\
$(41,32)$&$5$&$+1$&$0.964720247327619595$&$+1$\\
\bottomrule
\end{tabular}
\end{table}

\begin{corollary}[Counterexamples to the positive height reading]
\label{cor:height-counterexamples}
In each of the seven rows of Table \ref{tab:determinant-examples} with
$\sigma_\chi=-1$, no nonzero quotient built solely from a
positive-semidefinite Hermitian height Gram determinant and positive real
normalization factors can have sign equal to $\sigma_\chi$.
\end{corollary}

\begin{proof}
Corollary \ref{cor:parity-determinant} and the strict interval enclosures
give $\sigma_\chi=-1$. Theorem \ref{thm:height-obstruction} shows that every
such nonzero quotient is positive.
\end{proof}

\section{General Artin phases and the required arithmetic orientation}
\label{sec:general-phases}

The determinant theorem above uses modular symbols and is therefore specific to
Dirichlet twists of elliptic curves. This section isolates the additional input
required for a general Artin twist. The analytic functional equation and its
local constants determine a reflection ratio, whereas an arithmetic phase
formula requires a normalized coefficient-space vector together with its
archimedean evaluation.

\subsection{The analytic phase and the residual binary choice}

\begin{proposition}[Continuous real-ray phase]\label{prop:general-phase-integral}
Let $L$ be holomorphic and zero-free on the real ray $1<s<\infty$, and
meromorphic at $s=1$ with leading expansion
\[
 L(s)=z(s-1)^m+O((s-1)^{m+1}),\qquad z\neq0,\quad m\in\ZZ_{\geq0}.
\]
Assume that $L(s)\to1$ as $s\to+\infty$ and that $(L'/L)(s)$ decays
exponentially on the real ray. Then $\IM(L'/L)$ extends continuously to
$s=1$, is absolutely integrable on $[1,\infty)$, and
\begin{equation}\label{eq:general-phase-integral}
 \frac{z}{\abs z}
 =\exp\!\left(-i\int_1^\infty\IM\frac{L'(s)}{L(s)}\,ds\right).
\end{equation}
\end{proposition}

\begin{proof}
Write $L(s)=(s-1)^m h(s)$ near $s=1$, where $h$ is holomorphic and
$h(1)=z$. Then
\[
 \frac{L'}L(s)=\frac{m}{s-1}+\frac{h'}h(s).
\]
The first summand is real for real $s>1$, and the second is bounded near $1$.
Consequently $\IM(L'/L)$ extends continuously to $s=1$. Exponential decay at
infinity therefore gives absolute integrability on the whole ray.

Because $L$ is zero-free on the simply connected ray and tends to $1$, it has a
unique continuous logarithm
\[
 \log L(s)=\log\abs{L(s)}+i\vartheta(s)
\]
satisfying $\vartheta(s)\to0$ as $s\to+\infty$. Differentiation gives
$\vartheta'(s)=\IM(L'/L)(s)$. For $1+\delta<R$,
\[
 \vartheta(1+\delta)-\vartheta(R)
 =\int_{1+\delta}^{R}\IM\frac{L'}L(s)\,ds.
\]
Since $(s-1)^m>0$ on the ray, the limiting argument at $s=1$ is the argument of
$z$. Taking $R\to\infty$ and then $\delta\to0$ proves
\eqref{eq:general-phase-integral}.
\end{proof}

Formula \eqref{eq:general-phase-integral} is the real-ray phase formula of
\cite[\S10.2]{OpenAIArtin}. It determines the phase analytically, but it is not
an arithmetic formula in classical periods, regulators, and finite arithmetic
invariants. The distinction is already visible in Theorem
\ref{thm:two-rays} and Corollary \ref{cor:orbit-product}: the functional
equation gives $z/\bar z=\mu$ and $z^2=\mu\abs z^2$, while both $z$ and $-z$
satisfy these identities. In particular, local $L$-factors and local
$\varepsilon$-factors, even when supplemented by the leading modulus, do not
select between the two rays.

The Serre-factor and pure-representation statements formalized in \cite{gln}
concern local factors, Deligne local constants, automorphic matching, and
completed functional equations. These are precisely the inputs for Theorem
\ref{thm:two-rays}; they do not, by their statements, include an archimedean
period-regulator evaluation of an individual leading coefficient. They
therefore do not remove the binary choice in Corollary
\ref{cor:orbit-product}.

\subsection{Period comparisons and coefficient-space bases}

\begin{definition}[Coefficient-space presentation]\label{def:coefficient-presentation}
Let $E$ be a number field, and let $\mathscr D$ be a one-dimensional
$E$-vector space. For each embedding $a:E\hookrightarrow\CC$, let
\[
 \rho_a:\mathscr D\otimes_{E,a}\CC\longrightarrow\CC
\]
be a $\CC$-linear map. A leading coefficient $z_a$ has the
\emph{coefficient-space presentation} $(\mathscr D,\rho,\mathfrak z)$ if
$\mathfrak z\in\mathscr D\setminus\{0\}$ and
\[
 z_a=\rho_a(\mathfrak z\otimes1)\qquad(a:E\hookrightarrow\CC).
\]
A basis $b$ of $\mathscr D$ is called an \emph{arithmetic orientation} of the
presentation, and the scalar $\alpha\in E^\times$ defined by
$\mathfrak z=\alpha b$ is its normalized coefficient.
\end{definition}

\begin{theorem}[Basis-phase formula]\label{thm:basis-phase}
In the notation of Definition \ref{def:coefficient-presentation}, fix an
arithmetic orientation $b$ and write $\Omega_a=\rho_a(b\otimes1)$. Then
\[
 z_a=\Omega_a\,a(\alpha)
\]
and, whenever $z_a\neq0$,
\begin{equation}\label{eq:basis-phase}
 \frac{z_a}{\abs{z_a}}
 =\frac{\Omega_a}{\abs{\Omega_a}}
  \frac{a(\alpha)}{\abs{a(\alpha)}}.
\end{equation}
If $\mu_a=z_a/\bar z_a$ is known and $u_a^2=\mu_a$, this is equivalently
\[
 z_a=\sigma_a u_a\abs{z_a},\qquad
 \sigma_a=\sgn\!\left(\overline{u_a}\,
 \Omega_a\,a(\alpha)\right),
\]
where the argument of $\sgn$ is a nonzero real number by Theorem
\ref{thm:two-rays}.
\end{theorem}

\begin{proof}
Since $\mathscr D$ is one-dimensional and $b\neq0$, there is a unique
$\alpha\in E^\times$ with $\mathfrak z=\alpha b$. Extending scalars along $a$
and using $\CC$-linearity give
\[
 z_a=\rho_a((\alpha b)\otimes1)
 =a(\alpha)\rho_a(b\otimes1)=\Omega_a a(\alpha).
\]
Taking arguments proves \eqref{eq:basis-phase}. The two-ray decomposition
\eqref{eq:two-rays} shows that $\bar u_a z_a$ is real and has sign $\sigma_a$;
substituting $z_a=\Omega_a a(\alpha)$ gives the second formula.
\end{proof}

Equation \eqref{eq:basis-phase} reduces the arithmetic phase problem to two
explicit objects: the archimedean period-regulator value $\Omega_a$ and the
coefficient $\alpha$ in a fixed arithmetic basis. For finite-image Artin
representations and their Tate twists, a coefficient-space presentation of this
form, with integral determinant bases, is the subject of
\cite[the two main theorems]{OpenAISigned}. That setting is the motive
$h^0(\operatorname{Spec}F)$ twisted by an Artin representation. The subsequent
comparison with the Breuning--Burns leading-term classes in \cite{HeJianArtin}
has the same Artin scope. Neither assertion supplies the corresponding
presentation for the central leading coefficient of the tensor motive
$h^1(A)\otimes\tau$ attached to an abelian variety $A$ and a general Artin
representation $\tau$.

The necessity of fixing the basis is not a matter of notation.

\begin{proposition}[Period-scaling gauge]\label{prop:period-gauge}
Let $z=\Omega\alpha$ with $\Omega,\alpha\in\CC^\times$. For every
$c\in\CC^\times$, the same product has the presentation
$z=(c\Omega)(c^{-1}\alpha)$, but
\[
 \frac{c\Omega}{\abs{c\Omega}}
 =\frac{c}{\abs c}\frac{\Omega}{\abs\Omega}.
\]
Hence the phase of the period factor can be changed arbitrarily without
changing $z$. A period or comparison isomorphism alone cannot determine the
individual phase unless a basis and its scalar normalization are fixed.
\end{proposition}

\begin{proof}
Both identities follow by direct substitution and by multiplicativity of
absolute values.
\end{proof}

The period-ring statements in \cite{gln} treat divided-power envelopes,
admissibility, filtrations, and comparison functors for crystalline and
semistable representations. These functors preserve the specified Galois and
monodromy operations, but they do not choose a trivialization. Consequently,
they do not prescribe the scalar $\alpha$ in Theorem \ref{thm:basis-phase}.
Proposition \ref{prop:period-gauge} shows why the existence of such a comparison
cannot, by itself, close the phase problem.

\subsection{Unitary spectral gauge}

The same obstruction has a precise spectral form. Let $H$ be a complex Hilbert
space and let $U(t)$ be a strongly continuous one-parameter unitary group on
$H$. For $s\in\CC$, define the spectral eigenspace
\begin{equation}\label{eq:spectral-eigenspace}
 H_s:=\{v\in H:U(t)v=e^{(s-1/2)t}v\ \text{for every }t\in\RR\}.
\end{equation}

\begin{proposition}[Unitary phase invariance]\label{prop:spectral-gauge}
For every $c\in\CC$ with $\abs c=1$, multiplication by $c$ is a unitary
isomorphism $H_s\to H_s$. Thus all spectral dimensions, zero multiplicities,
and eigenspace relations expressed solely through \eqref{eq:spectral-eigenspace}
are invariant under the global phase gauge $v\mapsto cv$. Such data cannot by
themselves assign a phase to a nonzero leading coefficient.
\end{proposition}

\begin{proof}
For $v\in H_s$, linearity gives
\[
 U(t)(cv)=cU(t)v=e^{(s-1/2)t}(cv),
\]
so $cv\in H_s$. Multiplication by $c$ preserves the inner product and has
unitary inverse $c^{-1}$. All assertions follow.
\end{proof}

A spectral interpretation of zeros can therefore supply orders and
multiplicities, but an individual special-value phase requires an additional
normalized vector, determinant-line section, or trace pairing whose evaluation
is the leading coefficient. Proposition \ref{prop:spectral-gauge} rules out
deducing that normalization from unitary spectral data alone.

\begin{remark}[Exact remaining input for general Artin twists]
For a general summand $L(A/K,\tau,s)$, Theorem \ref{thm:basis-phase} supplies a
phase formula as soon as one constructs the coefficient-space presentation and
an arithmetic orientation. Section \ref{sec:arithmetic-orientation} constructs
the weight-one fundamental line, its signed period--height evaluation, and the
oriented compact-cohomology candidate. The remaining input is the calibration
of that candidate against the actual leading coefficient. This is stronger
than a root-number calculation and is not supplied by local constants, period
ring comparisons, zero-counting spectral statements, or a relative $K_0$
identity alone. For Dirichlet twists of modular elliptic curves at nonzero
central value, Theorem \ref{thm:signed-determinant} supplies the required
oriented arithmetic input instead, through finite modular-symbol arithmetic.
\end{remark}

\section{Arithmetic orientations of \texorpdfstring{$h^1(A)\otimes\tau$}{tensor motives}}
\label{sec:arithmetic-orientation}

This section constructs the coefficient line and its classical real evaluation
for an arbitrary Artin twist of an abelian variety.  It then isolates the
integral orientation needed to turn that line into a presentation of the
individual leading coefficients.  The distinction between the unconditional
formalism and the additional calibration input is stated explicitly.

\subsection{The weight-one fundamental line}

Let $A/K$ be an abelian variety over a number field, and let $\tau$ be a
finite-image representation with coefficients in a number field $E$.  Write
\[
 V=h^1(A)\otimes\tau,\qquad V^!=V^\vee(1).
\]
For $a:E\hookrightarrow\CC$, write $L_a(V,s)=L(A/K,\tau_a,s)$ and let
$L_a^*(V,1)$ denote its first nonzero Taylor coefficient at $s=1$.  Thus the
homological normalization used in some period papers, in which the center is
$0$, is recovered by replacing $s$ by $s-1$.

Induce $V$ to $\QQ$.  Let $B$ be its plus Betti space, $t$ its de Rham
quotient by $\Fil^0$, and $U$ the space of finite extension classes of the
unit by $V$.  Use primed notation for $V^!$.  Since $V$ and $V^!$ have weight
one, their global invariant spaces vanish.  The fundamental line is therefore
\begin{equation}\label{eq:tensor-fundamental-line}
 \mathscr D_E(V)=[B\oplus U]\,[t\oplus(U')^\vee]^{-1},
\end{equation}
where $[X]$ denotes the graded determinant over $E$.  At a coefficient prime
$\lambda$, the Galois realizations of $U$ and $U'$ are the Bloch--Kato Selmer
spaces.  For an Artin twist, these spaces are the corresponding isotypic
components of the Mordell--Weil groups of $A$ and $A^\vee$ after finite base
change.

For each $a$, let
\[
 b_{V,a}:B_a\longrightarrow t_a
\]
be projection of the Betti--de Rham comparison to the tangent quotient, and
let
\[
 H_{V,a}:U_a\longrightarrow(U'_a)^\vee
\]
be the pairing induced by the N\'eron--Tate height, with the extension class
in $U$ placed first.  Define
\begin{equation}\label{eq:tensor-real-evaluation}
 e_a=\det\bigl(b_{V,a}\oplus(-H_{V,a})\bigr):
 \mathscr D_E(V)\otimes_{E,a}\CC\xrightarrow{\sim}\CC .
\end{equation}

\begin{proposition}[Classical period--regulator evaluation]
\label{prop:tensor-real-evaluation}
The map \eqref{eq:tensor-real-evaluation} is an isomorphism.  In ordered bases
of $B,U,t,(U')^\vee$, its coordinate is
\begin{equation}\label{eq:tensor-period-regulator}
 \det(b_{V,a}\oplus-H_{V,a})
 =(-1)^r\det b_{V,a}\det H_{V,a},
 \qquad r=\dim_E U.
\end{equation}
Replacing the ordered bases multiplies the fundamental-line frame and
\eqref{eq:tensor-period-regulator} by the same determinant ratio.  In
particular, their ratio is basis independent.
\end{proposition}

\begin{proof}
For a pure Hodge structure of weight one, every Hodge component has labels
$(0,1)$ or $(1,0)$.  Complex conjugation exchanges the two labels.  Projection
to the tangent quotient is therefore injective on the plus Betti space and has
the same dimension as its target, proving that $b_{V,a}$ is an isomorphism.
The N\'eron--Tate height is a nondegenerate bilinear pairing on the real
Mordell--Weil spaces of $A$ and $A^\vee$.  Restricting it to contragredient
Artin-isotypic components and inducing to $\QQ$ gives a perfect pairing between
$U_a$ and $U'_a$; hence $H_{V,a}$ is an isomorphism.  The determinant of a
direct sum of two isomorphisms is nonzero, which proves the first assertion.
The displayed coordinate follows from $\det(-H_{V,a})=(-1)^r\det H_{V,a}$.
Under a basis change, the source and target determinant ratios multiply the
frame of \eqref{eq:tensor-fundamental-line} and the coordinate of its real
evaluation by the same factor.  Their ratio is therefore basis independent.
\end{proof}

The sign in $-H_{V,a}$ is part of the orientation.  With the ordered Poincar\'e
Chern pairing, positive Kummer classes, and cup product by the compact lift
first, it agrees with the signed abelian-variety evaluation
$P_A\det(-H_A)$.  Taking $+H_{V,a}$ instead multiplies the evaluation by
$(-1)^r$.

\subsection{Oriented compact cohomology and the calibration condition}

For a prime $p$ and a stable lattice $T\subset V_p$, let
$\Delta_{K,S}(T)$ be the shifted determinant of the compact complex
\[
 \fib\!\left(C^\bullet(\Gamma_{K,S},T)\longrightarrow
 \bigoplus_{v\in S\cup S_\infty}C^\bullet(\Gamma_v,T)\right)[1].
\]
Here $S$ contains the places above $p$, the ramified places, and the bad places
of $A$. A signed Selmer-complex comparison is a map
\begin{equation}\label{eq:compact-fundamental-comparison}
 c_{\lambda,S}:\Delta_{K,S}(T)\otimes\QQ_p
 \xrightarrow{\sim}\mathscr D_E(V)\otimes_E E_\lambda
\end{equation}
obtained by inserting the Bloch--Kato local conditions and comparing their
determinants with those of the global Selmer complex. Its sign conventions are
positive local insertion, the global component on finite classes, and cup
product with the compact lift first; enlarging $S$ introduces the identity
volume of the added Euler pair. The oriented constructions below take this map
as an explicit input. The comparison is asserted in the weight-one case in
\cite[\S\S3--4]{OpenAIPeriods}; it is not used as an unconditional theorem in
the preceding sections.

\begin{definition}[Absolute orientation]\label{def:absolute-orientation}
An \emph{absolute orientation} $\omega_p$ over $K$ is a compatible family of
integral bases of $\Delta_{K,S}(T)$ for finite-image regular coefficients and
for their projective coefficient evaluations.  Compatibility includes
coefficient change, induction and Shapiro isomorphism, determinant additivity,
and identity-volume insertion when $S$ increases.  Its evaluation on $T$ is
written $\omega_{K,p,S}(T)$.
\end{definition}

Existence and the precise functorial properties of such systems are the
content of the existence and evaluation theorems for absolute orientations in
\cite{OpenAILeading}.  That external input is
invoked only when explicitly stated.  Once $\omega_p$ is fixed, put
\begin{equation}\label{eq:oriented-leading-candidate}
 z_{V,\omega_p}:=c_{\lambda,S}\bigl(\omega_{K,p,S}(T)\bigr)
 \in\mathscr D_E(V)\otimes_E E_\lambda .
\end{equation}

\begin{hypothesis}[Calibration of the oriented vector]\label{hyp:tensor-calibration}
For every $\lambda$ and every stable lattice $T$, the vector
\eqref{eq:oriented-leading-candidate} lies in the canonical image of
$\mathscr D_E(V)$ and is independent of $\lambda$ and $p$.  Denote the common
vector by $z_V$.  For every $a:E\hookrightarrow\CC$,
\begin{equation}\label{eq:tensor-calibration}
 e_a(z_V)=L_a^*(V,1).
\end{equation}
\end{hypothesis}

\begin{proposition}[Untwisted real calibration under the signed-generator input]
\label{prop:untwisted-real-calibration}
Assume the signed-generator and compact-comparison assertions of
\cite[Theorems 1.2 and 10.4]{OpenAILeading}. Let $\tau$ be trivial, so that
$V=h^1(A)$ for an abelian variety $A/F$. After deleting the Euler factors at
an admissible $S$ on both sides, there is a common rational vector $z_{A/F}$
such that
\[
 e_a(z_{A/F})=L_{a,S}^*(A/F,1)
\]
at every complex embedding, and its image in the compact determinant is an
integral basis at every finite place. The vector is independent of the
coefficient prime and is compatible with enlargement of $S$ and with transport
from $\operatorname{Res}_{F/\QQ}A$. In particular, within this normalization,
no further hypothesis is needed to identify the real evaluation of the
untwisted recovered vector with its truncated leading $L$-coefficient.
\end{proposition}

\begin{proof}
Theorem 1.2 of \cite{OpenAILeading} gives rationality of the ratio of the
truncated leading coefficient to the signed period--height evaluation and
independence of the generator from the period and height bases. Theorem 10.4
of the same work identifies this generator with the integral compact
determinant and proves its compatibility with enlargement of $S$. Transport
from $\operatorname{Res}_{F/\QQ}A$ gives the statement over $F$. These are
precisely the real and finite evaluations of $z_{A/F}$ in the untwisted case.
Euler-factor transport, including the prescribed identity volumes, is part of
the same comparison and therefore requires no separate real-calibration input.
\end{proof}

\begin{theorem}[Oriented coefficient-space presentation]
\label{thm:oriented-tensor-presentation}
Assume Hypothesis \ref{hyp:tensor-calibration}.  Then $z_V$ is an $E$-basis of
$\mathscr D_E(V)$ and gives a coefficient-space presentation of all individual
leading coefficients.  If $b$ is any $E$-basis of $\mathscr D_E(V)$ and
$z_V=\alpha b$ with $\alpha\in E^\times$, then
\begin{equation}\label{eq:tensor-signed-leading-formula}
 L_a^*(V,1)=\det\bigl(b_{V,a}\oplus-H_{V,a}\bigr)\,a(\alpha).
\end{equation}
Consequently
\begin{equation}\label{eq:tensor-arithmetic-phase}
 \frac{L_a^*(V,1)}{\abs{L_a^*(V,1)}}
 =\frac{\det(b_{V,a}\oplus-H_{V,a})}
        {\abs{\det(b_{V,a}\oplus-H_{V,a})}}
  \frac{a(\alpha)}{\abs{a(\alpha)}}.
\end{equation}
Moreover, $z_V\otimes1$ is the image of the integral compact basis under
\eqref{eq:compact-fundamental-comparison}.
\end{theorem}

\begin{proof}
Nonvanishing of $e_a$ in Proposition \ref{prop:tensor-real-evaluation} and
$L_a^*(V,1)\neq0$ imply $z_V\neq0$.  Since $\mathscr D_E(V)$ has dimension
one, $z_V$ is an $E$-basis and $\alpha$ exists uniquely.  Apply $e_a$ to
$z_V=\alpha b$.  Complex linearity and \eqref{eq:tensor-calibration} give
\eqref{eq:tensor-signed-leading-formula}; dividing by the nonzero modulus
gives \eqref{eq:tensor-arithmetic-phase}.  The final assertion is the finite
place part of Hypothesis \ref{hyp:tensor-calibration}.
\end{proof}

\begin{corollary}[Leading modulus and height regulator]
\label{cor:tensor-leading-modulus}
Assume Hypothesis \ref{hyp:tensor-calibration}, and let $z_V=\alpha b$ as in
Theorem \ref{thm:oriented-tensor-presentation}. For every
$a:E\hookrightarrow\CC$,
\begin{equation}\label{eq:tensor-leading-modulus}
 \abs{L_a^*(V,1)}
 =\abs{\det b_{V,a}}\,\abs{\det H_{V,a}}\,\abs{a(\alpha)}.
\end{equation}
Thus, after calibration, the leading modulus has a single period--height
formula; no additional unsigned regulator identity is required.
\end{corollary}

\begin{proof}
Take absolute values in \eqref{eq:tensor-signed-leading-formula}. Proposition
\ref{prop:tensor-real-evaluation} expresses the archimedean determinant as
$(-1)^r\det b_{V,a}\det H_{V,a}$, and the sign has modulus one.
\end{proof}

Formula \eqref{eq:tensor-signed-leading-formula} compares the oriented
construction with classical equivariant periods and height regulators.  The first factor is
the signed archimedean period--regulator value, while $\alpha$ is the algebraic
coordinate of one common leading vector.  Neither factor is defined without
the ordered fundamental-line conventions above.

\subsection{The exact \texorpdfstring{$K_1$}{K1} freedom}

The integral determinant comparison also describes what happens when the
orientation changes.  Let $F/K$ be finite Galois with group $G$, and let
$T_p(A)\otimes\ZZ_p[G]$ have diagonal Galois action and right regular
$G$-action.  Its $\tau$-specialization is a lattice in $V_p$.

\begin{proposition}[Orientation gauge on a tensor motive]
\label{prop:tensor-k1-gauge}
Suppose that two absolute orientations are related on regular coefficients by
a compatible class represented by a unit
\[
 u\in\ZZ_p[[\Gamma_K]]^\times .
\]
Then their candidates \eqref{eq:oriented-leading-candidate} satisfy
\begin{equation}\label{eq:tensor-gauge}
 z_{V,\omega'_p}
 =\det\!\bigl((\rho_{T_p(A)}\otimes\tau)(u)\bigr)\,z_{V,\omega_p}.
\end{equation}
The determinant is taken on the tensor representation, not merely on $\tau$.
If one orientation is calibrated, the other is calibrated on $V$ precisely
when this determinant equals one.
\end{proposition}

\begin{proof}
By the assumed coefficient compatibility, evaluation of the orientation change
on a lattice $T$ is the class of $\rho_T(u)$. Specializing the regular
coefficient to $\tau$ gives $T=T_p(A)\otimes\tau$. On a field-valued
one-dimensional determinant line, the resulting $K_1$-class acts through the
determinant of this matrix, proving \eqref{eq:tensor-gauge}. If $\omega_p$ is
calibrated, both sides of \eqref{eq:tensor-calibration} are fixed numbers, so
calibration of $\omega'_p$ is equivalent to unit ratio one. The proposition
does not assert that every pair of absolute orientations admits such a global
unit representative; that representation is part of the hypothesis.
\end{proof}

There is a parallel statement for the classical relative $K_0$ formulation.
Let $\Omega_{\omega_\bullet}(A_{F/K})$ be the equivariant period element and
let $\mathfrak a\in K_1(\RR[G])$ be an arithmetic candidate satisfying
\[
 \partial_G(\mathfrak a)
 =\chi_G(\mathrm{SC}_{S,\omega_\bullet},h_{A,F})+\mu_S .
\]

\begin{proposition}[Arithmetic candidate times an integral unit]
\label{prop:relative-k1-decomposition}
Assume that the leading-coefficient and period elements are defined in
$K_1(\RR[G])$ and that part (iv) of the refined equivariant BSD formula holds.
Then there exists $u\in K_1(\ZZ[G])$ such that
\begin{equation}\label{eq:relative-k1-decomposition}
 \frac{L_S^*(A_{F/K},1)}{\Omega_{\omega_\bullet}(A_{F/K})}
 =i(u)\,\mathfrak a
 \qquad\text{in }K_1(\RR[G]).
\end{equation}
Thus, in a character component $\psi$,
\begin{equation}\label{eq:relative-phase-components}
 L_S^*(A,\check\psi,1)
 =\operatorname{Nrd}(u)_\psi\,\Omega_{\omega_\bullet,\psi}\mathfrak a_\psi .
\end{equation}
Conversely, any $u\in K_1(\ZZ[G])$ leaves the relative $K_0$ identity
unchanged.
\end{proposition}

\begin{proof}
The refined formula says that $L_S^*/\Omega_{\omega_\bullet}$ and $\mathfrak a$
have the same image under $\partial_G$.  Exactness of
\[
 K_1(\ZZ[G])\xrightarrow{i}K_1(\RR[G])
 \xrightarrow{\partial_G}K_0(\ZZ[G],\RR[G])
\]
therefore gives \eqref{eq:relative-k1-decomposition}.  Applying the reduced
norm gives \eqref{eq:relative-phase-components}.  Conversely, exactness gives
$\partial_G(i(u))=1$, so multiplication by $i(u)$ cannot alter the boundary
identity.  The boundary formulation and its reduced-norm ambiguity are those
of \cite[Conjecture 3.3 and Remark 3.8]{BMC}.
\end{proof}

In particular, $-1\in K_1(\ZZ[G])$ has trivial boundary and changes the sign
in every odd-dimensional character component.  This proves that the relative
$K_0$ formula alone cannot select an individual arithmetic phase.
Proposition \ref{prop:relative-k1-decomposition} also explains why a genuine
solution must specify a normalized $K_1$ lift, or equivalently verify
Hypothesis \ref{hyp:tensor-calibration} for a chosen absolute orientation.

\subsection{The potentially abelian case and its boundary}

\begin{hypothesis}[Potentially abelian calibration]
\label{hyp:pure-potentially-abelian}
Suppose that $V$ becomes a sum of rank-one coefficients after a finite base
change and an extension of $E$.  Then the absolute orientation fixed by the
signed Artin prescription satisfies Hypothesis
\ref{hyp:tensor-calibration} for $V$, for every integral Tate twist and every
finite-image tensor product.
\end{hypothesis}

This is precisely the individual-leading-term and signed-integral-basis input
claimed in \cite[Theorems 1.1 and 1.2]{OpenAIPeriods}.  Its proof uses Brauer
induction to reduce to algebraic Hecke lines.  Under this hypothesis, Theorem
\ref{thm:oriented-tensor-presentation} applies to every potentially abelian
$A$, including every CM abelian variety, and to all of its Artin twists.

\begin{proposition}[The non-CM case is not covered by Hecke descent]
\label{prop:non-cm-scope}
Let $A/\QQ$ be a non-CM elliptic curve.  Then $h^1(A)\otimes\tau$ is not
potentially abelian for any nonzero finite-image $\tau$.  In particular, Hypothesis
\ref{hyp:pure-potentially-abelian} does not supply a general non-CM phase
formula.
\end{proposition}

\begin{proof}
Serre's open-image theorem \cite{SerreOpenImage} implies that, for every fixed
finite extension $M/\QQ$ and every sufficiently large $\ell$ unramified in
$M$, the image of $\Gamma_M$ on $A[\ell]$ is $\GL_2(\mathbf F_\ell)$.
Indeed, the image of $\Gamma_M$ is open in $\GL_2(\ZZ_\ell)$, and its reduction
is full after excluding the finitely many additional primes at which that open
subgroup has proper reduction.  For $\ell\geq3$, $\GL_2(\mathbf F_\ell)$ is
nonabelian.  After a further finite extension on which $\tau$ is trivial,
abelianness of the action on $h^1(A)\otimes\tau$ would force abelian action on
$h^1(A)$, contradicting these full residual images.  Hence no Hecke-line
decomposition of the kind used in Hypothesis
\ref{hyp:pure-potentially-abelian} exists in general.
\end{proof}

The remaining general problem is therefore not the definition of
\eqref{eq:tensor-fundamental-line} or \eqref{eq:tensor-real-evaluation}, both
of which are now fixed.  It is precisely the calibration of the oriented
compact vector for non-potentially-abelian coefficients.

\subsection{Finite-character interpolation and rank-zero reduction}
\label{subsec:rank-zero-reduction}

The determinant of an orientation change satisfies an integral interpolation
property.  The argument isolates the numerical step in the rank-zero comparison
of \cite[\S4]{OpenAIComparisons} and assumes no leading-term calibration.  The
property is valid for arbitrary abelian homology, although the rank-zero
nonvanishing input used below is available only in the potentially abelian
case.  In this subsection $X=eH_1(A)$ denotes a split summand of first
homology, with center $0$, and
\[
 X(F)=e\bigl(A(F)\otimes_{\ZZ}\overline{\QQ}\bigr),\qquad
 r_F(X)=\dim_{\overline{\QQ}}X(F),\qquad X^!=X^\vee(1).
\]
The rank of $X$ over $F$ is $r_F(X)$, and
$d_u(X)=\det(u\mid X_p)$.  The analytic convention is related to that of
\eqref{eq:tensor-fundamental-line} by $L(H_1(A),s)=L(A,s+1)$.

\begin{lemma}[Finite-character interpolation]
\label{lem:finite-character-interpolation}
Let $\mathcal O$ be the integers of a finite extension of $\QQ_p$ of
ramification index $e$, and let $\rho$ be a representation of $\Gamma_F$ on a
finite free $\mathcal O$-module.  Let $C=\langle\gamma\rangle$ be a cyclic
$p$-power quotient of $\Gamma_F$.  For a finite-order character $\chi$ of $C$,
write
\[
 d_u(\rho\otimes\chi)=\det(u\mid\rho\otimes\chi),
 \qquad u\in\ZZ_p[[\Gamma_F]]^\times .
\]
Fix $r\geq1$, and choose $er$ characters of pairwise distinct nontrivial
orders.  If two units $u,v$ satisfy
\[
 d_u(\rho\otimes\chi)\equiv d_v(\rho\otimes\chi)\pmod{p^r}
\]
for every chosen character, with congruence in the integers of
$\overline{\QQ}_p$, then
\[
 d_u(\rho)\equiv d_v(\rho)\pmod{p^r}.
\]
\end{lemma}

\begin{proof}
On $\rho\otimes\mathcal O[C]$, let $g\in\Gamma_F$ act by
$\rho(g)[\bar g]$.  Continuity extends this action to
$\ZZ_p[[\Gamma_F]]$.  Hence the difference of the two determinants on this
regular coefficient can be written as $f([\gamma]-1)$ for a polynomial
$f(T)=\sum_i f_iT^i\in\mathcal O[T]$.  Evaluation at the trivial character and
at $\chi$ gives respectively
\[
 d_u(\rho)-d_v(\rho)=f(0),\qquad
 d_u(\rho\otimes\chi)-d_v(\rho\otimes\chi)
 =f(\chi(\gamma)-1).
\]

Normalize the valuation by $v(p)=e$.  If $\chi$ has order $p^b$, then
\[
 t_\chi:=v(\chi(\gamma)-1)=\frac{e}{p^{b-1}(p-1)},
\]
so the chosen characters give $er$ distinct positive values $t_\chi$.  Suppose
$v(f_0)<er$.  At each selected $t=t_\chi$, the hypothesis implies
$v(f(t))\geq er$, whereas
\[
 \min_i\bigl(v(f_i)+it\bigr)\leq v(f_0)<er.
\]
Thus at least two indices attain the minimum.  As $t$ decreases, the least
minimizing index can only increase.  At a tie, the difference between the
first and last minimizing coefficient valuations is a positive integer, since
these valuations are integral.  Starting from index zero at sufficiently large
$t$, the total possible drop is at most $v(f_0)$.  Consequently there can be at
most $v(f_0)<er$ distinct selected ties, contradicting the existence of a tie
at every one of the $er$ values $t_\chi$.  Therefore $v(f_0)\geq er$, which is
the asserted congruence.
\end{proof}

\begin{proposition}[Rank-zero determinants recover the untwisted determinant]
\label{prop:rank-zero-determinant-recovery}
Let $X/F$ be a simple split potentially abelian summand of abelian homology.
Assume the simultaneous-nonvanishing input for algebraic Hecke lines in
\cite[Theorem 59.1]{OpenAIPeriods}.  For every prime $p$
and every $r\geq1$, there is a finite list of finite-order characters $\chi$
such that each $X\otimes\chi$ is simple, potentially abelian, of rank zero,
and not isomorphic to its Tate dual, and such that the determinants
$d_u(X\otimes\chi)$ modulo $p^r$ on this list determine $d_u(X)$ modulo $p^r$
for every $u\in\ZZ_p[[\Gamma_F]]^\times$.  One list works at every coefficient
embedding above $p$.  In particular, if $d_u(X\otimes\chi)=1$ on the lists
for every $r$, then $d_u(X)=1$.
\end{proposition}

\begin{proof}
Choose a finite extension $L/F$, Galois over $\QQ$, over which $X$ splits
into algebraic Hecke lines of arithmetic weight one.  The simultaneous
nonvanishing input gives a threshold $s$ and, for every sufficiently large
$\nu$, a cyclic extension $C_\nu/\QQ$ of degree $p^\nu$, totally ramified at a
prime split in $L$.  Thus $C_\nu\cap L=\QQ$.  A character of
$\Gal(C_\nu/\QQ)$ of order greater than $p^s$ retains its order over $F$ and
$L$, and the cited nonvanishing theorem makes every Hecke constituent of
$X\otimes\chi$ over $L$ have zero finite Selmer space.  The Kummer injection
from the point space into the finite Selmer space then gives rank zero over
$L$, and restriction of the point space to $F$ proves rank zero over $F$.
Simplicity and potential abelianity are unchanged by a one-dimensional twist.

Let $b=\dim X_p$.  If $X\otimes\chi$ were isomorphic to its Tate dual,
comparing determinants would give
\begin{equation}\label{eq:self-dual-character-bound}
 \chi^{2b}=\epsilon^b(\det X_p)^{-2},
\end{equation}
where $\epsilon$ is the $p$-adic cyclotomic character.  The right side is
fixed, while the order of the left side is unbounded as the $p$-power order of
$\chi$ increases.  Let $e$ be the largest ramification index above $p$ of a
number field defining the projector of $X$.  Choose $\nu$ so that the last $er$
nontrivial character orders both exceed $p^s$ and exclude
\eqref{eq:self-dual-character-bound}.  Taking one character of each order and
applying Lemma \ref{lem:finite-character-interpolation} proves the congruence
assertion.  The final assertion follows by letting $r$ tend to infinity and
using $p$-adic separatedness.
\end{proof}

\begin{corollary}[Calibration at arbitrary order reduces to rank zero]
\label{cor:potentially-abelian-rank-reduction}
Let $\omega_p$ be the signed reference orientation satisfying Hypothesis
\ref{hyp:pure-potentially-abelian}, and let $\omega'_p$ be another absolute
orientation.  For a simple split potentially abelian $X$, suppose that the two
orientations agree on the rank-zero non-self-dual twists in Proposition
\ref{prop:rank-zero-determinant-recovery} at every precision.  Then their
oriented determinant vectors on $X$ coincide.  Consequently, with the period
and height evaluation fixed, calibration of $\omega'_p$ on $X$ is equivalent
to these rank-zero prescriptions.  The same conclusion applies to leading
terms of arbitrarily high vanishing order.
\end{corollary}

\begin{proof}
Write $u$ for the unit representing the change from $\omega_p$ to
$\omega'_p$.  Agreement on a test coefficient is equivalent to determinant
ratio one, by \eqref{eq:tensor-gauge}.  Proposition
\ref{prop:rank-zero-determinant-recovery} gives $d_u(X)\equiv1\pmod{p^r}$ for
every $r$, hence $d_u(X)=1$.  Equation \eqref{eq:tensor-gauge} therefore gives
equality of the two determinant vectors.  The reference vector is calibrated
by Hypothesis \ref{hyp:pure-potentially-abelian}; applying the same real
evaluation proves the calibration assertion.  No restriction on the rank, and
hence none on the vanishing order, is used in this final step.
\end{proof}

Lemma \ref{lem:finite-character-interpolation} also applies to a non-CM
elliptic coefficient.  For modular elliptic curves over $\QQ$, classical
nonvanishing and Selmer-group theorems supply the required twists without a
Hecke-line decomposition.

\begin{proposition}[Rank-zero twist tests for every modular elliptic curve]
\label{prop:modular-rank-zero-tests}
Let $E/\QQ$ be an elliptic curve and put $X=h^1(E)$.  For every prime $p$ and
every $r\geq1$, there is a finite list of Dirichlet characters $\chi$ of
pairwise distinct $p$-power orders, factoring through one cyclic quotient of
$\Gamma_{\QQ}$, such that:
\begin{enumerate}
 \item $L(E,\chi,1)\neq0$, the corresponding $\chi$-component of the
 $p$-primary Selmer group is finite, and $X\otimes\chi$ is not isomorphic to
 its Tate dual;
 \item for every $u,v\in\ZZ_p[[\Gamma_{\QQ}]]^\times$, agreement of
 $d_u(X\otimes\chi)$ and $d_v(X\otimes\chi)$ modulo $p^r$ on this list
 implies $d_u(X)\equiv d_v(X)\pmod{p^r}$.
\end{enumerate}
In particular, if sufficiently many of these explicitly existing rank-zero
twists are calibrated, their determinant values recover the determinant on
$X$ exactly.
\end{proposition}

\begin{proof}
For odd $p$, let $\Gamma_p$ be the procyclic group
$\Gal(\QQ(\mu_{p^\infty})/\QQ(\mu_p))$; for $p=2$, use
$\Gal(\QQ(\mu_{2^\infty})/\QQ(i))$.  Its finite-order characters are
Dirichlet characters of $p$-power conductor.  Rohrlich's cyclotomic-tower
theorem \cite{RohrlichCyclotomic} gives $L(E,\chi,1)\neq0$ for all but
finitely many such characters.  For every character with this nonvanishing,
Kato's theorem on the character components of Selmer groups
\cite[Theorem 14.2(2) and Corollary 14.3]{Kato2004} proves finiteness of the
corresponding $p$-primary component.

Equation \eqref{eq:self-dual-character-bound} applies to $X$ and excludes
Tate-self-duality once the order of $\chi$ is sufficiently large.  Choose $er$
characters of pairwise distinct orders above both finite thresholds, where
$e$ is the ramification index of a coefficient field for $X$ above $p$.  They
all factor through a sufficiently large finite cyclic quotient of
$\Gamma_p$.  Lemma \ref{lem:finite-character-interpolation} gives the second
assertion.  Letting $r$ tend to infinity proves the final assertion.
\end{proof}

Proposition \ref{prop:non-cm-scope} delimits only the Hecke-descent proof;
Proposition \ref{prop:modular-rank-zero-tests} shows that existence of
rank-zero tests is not the remaining obstruction for modular elliptic curves
over $\QQ$.  The unresolved step is to calibrate the oriented compact vectors
on those tests.  The modular-symbol formula in Theorem
\ref{thm:signed-determinant} determines an archimedean central value and its
sign under its stated hypotheses, but it does not identify that value with an
integral compact-cohomology orientation.  It therefore cannot be substituted
for the missing calibration.

\subsection{Classical integral tests and the remaining orientation ratio}
\label{subsec:classical-integral-tests}

There are classical integral rank-zero results, independent of the leading-term
preprints cited above. They do not cover the wild $p$-power interpolation list
in Proposition \ref{prop:modular-rank-zero-tests}, but they reduce the missing
comparison to a precise statement about two integral bases.

Let $E/\QQ$ be an elliptic curve with a modular parametrization
$\phi_E:X_0(N_E)\to E$, Manin constant $c(\phi_E)$, and positive real period
$\Omega_E^+$. Let $F/\QQ$ be a tamely ramified real abelian extension of
squarefree conductor $c$ prime to $N_E$, and put $G=\Gal(F/\QQ)$. The
regularized Mazur--Tate element $\Theta^{\mathrm{MT}}_{E,F}\in\QQ[G]$ is
characterized by
\begin{equation}\label{eq:mazur-tate-character}
 (\Theta^{\mathrm{MT}}_{E,F})_\psi
 =c(\phi_E)\frac{c\,L_c(E,\check\psi,1)\tau_c(\psi)}
 {c_\psi\,2\Omega_E^+}
\end{equation}
for every character $\psi$ of $G$, where $c_\psi$ is the conductor of $\psi$,
$L_c$ is truncated at the primes dividing $c$, and $\tau_c(\psi)$ is the
imprimitive Gauss sum. This is the character form of the definition in
\cite[\S11.1]{BMC}. Let $e_{F,0}$ be the sum of the primitive central
idempotents attached to characters for which $L(E,\check\psi,1)\neq0$.

\begin{theorem}[Classical integral rank-zero calibration tests]
\label{thm:classical-integral-tests}
Let $p$ be odd, and let $F'/\QQ$ be the maximal subfield of $F$ whose degree is
prime to $p$. Assume that $\Shaf(E/F')$ is finite and that:
\begin{enumerate}[label=\textup{(\alph*)}]
 \item $p$ is prime to $\#E(F')_{\mathrm{tors}}$;
 \item $p$ is prime to $N_E$ and to every Tamagawa number of $E$ at a prime
 dividing $N_E$;
 \item if $p\mid c$, then $p$ is prime to $\#E(\kappa_v)$ for every $p$-adic
 place $v$ of $F'$, and $E$ has good ordinary reduction at $p$;
 \item $p$ is prime to $\#E(\kappa_v)$ for every place $v$ of $F'$ whose
 residue characteristic divides $c$;
 \item $p$ is prime to $c(\phi_E)$.
\end{enumerate}
Then the following two assertions hold.
\begin{enumerate}
 \item The projection to the rank-zero idempotent component of the $p$-primary
 refined BSD identity in \cite[Conjecture 3.3(iv)]{BMC} is equivalent to the
 integral lattice identity
 \begin{equation}\label{eq:mazur-tate-fitting}
  \ZZ_p[G]\,\Theta^{\mathrm{MT}}_{E,F}
  =e_{F,0}\operatorname{Fit}^0_{\ZZ_p[G]}
  \bigl(\operatorname{Sel}_p(E/F)^\vee\bigr).
 \end{equation}
 \item If $L(E/F,1)\neq0$, the same refined identity is equivalent to the
 conjunction of
 \[
  \Theta^{\mathrm{MT}}_{E,F}\in
  \operatorname{Fit}^0_{\ZZ_p[G]}(\Shaf(E/F)[p^\infty])
 \]
 and the $p$-part of the BSD formula for $E/F'$.
\end{enumerate}
Moreover, if $L(E/\QQ,1)\neq0$, then for every natural number $n$ there are
infinitely many primes $p$, and for each such $p$ infinitely many fields $F$,
for which the hypotheses hold and the full $p$-primary refined identity in
\cite[Conjecture 3.3(iv)]{BMC} is valid. The fields can also be chosen so that
$p^n$ divides the exponent of $G$, the $p$-rank of $G$ is at least $n$, and
at least $n$ distinct primes divide both $\#G$ and the discriminant of $F$.
\end{theorem}

\begin{proof}
Parts (1) and (2) are respectively Theorem 11.4(i) and Theorem 11.4(ii) of
\cite{BMC}; their hypotheses (a)--(e) are exactly those displayed here. The
last assertion is Corollary 11.5 of \cite{BMC}. Equation
\eqref{eq:mazur-tate-character} is formula (122) of the same work. The
equivalence in part (1) identifies the lattice generated by the modular-symbol
leading vector with the Fitting determinant of the integral Selmer complex. In
rank zero the height matrix is empty, so this is an integral determinant
calibration rather than only an order-of-vanishing statement.
\end{proof}

When the conditions of Theorem \ref{thm:classical-integral-tests} hold, call the
vector represented by $\Theta^{\mathrm{MT}}_{E,F}$ the
\emph{modular-symbol integral vector}. After multiplication by the period and
Gauss normalization displayed in \eqref{eq:mazur-tate-character}, its
archimedean character values are the actual truncated central values, and its
finite-place integrality is \eqref{eq:mazur-tate-fitting}. The following proposition isolates
what is still needed for a previously prescribed absolute orientation.

\begin{proposition}[The one-scalar comparison on a rank-zero test]
\label{prop:modular-orientation-ratio}
Assume the equivalent conditions of Theorem
\ref{thm:classical-integral-tests}(1). Let $z_{F,\mathrm{MT}}$ be the
modular-symbol integral vector, and let $z_{F,\omega_p}$ be the integral vector
obtained from an absolute orientation $\omega_p$ on the same rank-zero
component. Suppose in addition that these two vectors are integral frames of
the same determinant line. Write their integral-basis ratio as
\[
 z_{F,\omega_p}=u_F\,z_{F,\mathrm{MT}},\qquad
 u_F\in K_1(\ZZ_p[G]e_{F,0}).
\]
For every $\psi$ in the support of $e_{F,0}$, the archimedean evaluation of
$z_{F,\omega_p}$, normalized by the period and Gauss factors in
\eqref{eq:mazur-tate-character}, agrees with that of $z_{F,\mathrm{MT}}$ and
hence with $L_c(E,\check\psi,1)$ if and only if
\begin{equation}\label{eq:modular-orientation-ratio}
 \operatorname{Nrd}(u_F)_\psi=1.
\end{equation}
Thus the missing calibration on this test is exactly one reduced-norm-one
condition for each nonvanishing character, not another proof of nonvanishing or
of Selmer finiteness.
\end{proposition}

\begin{proof}
The two vectors are integral frames of the same determinant line, so their
ratio has the stated $K_1$ form. Applying the reduced norm in the $\psi$-column
multiplies the archimedean evaluation by $\operatorname{Nrd}(u_F)_\psi$. After
the same normalization, the modular-symbol vector already evaluates to the
actual truncated central value by \eqref{eq:mazur-tate-character}. Since that value is nonzero on the support of
$e_{F,0}$, equality holds precisely when the reduced-norm coordinate is one.
\end{proof}

The final assertion of Theorem \ref{thm:classical-integral-tests} therefore
provides infinitely many calibrated modular-symbol integral vectors on rank-zero
coefficients whose underlying abelian homology may be non-potentially abelian.
Proposition \ref{prop:modular-orientation-ratio} measures the comparison with
any prescribed absolute orientation.

The interpolation characters in Proposition
\ref{prop:modular-rank-zero-tests} have arbitrarily high $p$-power conductor and
are generally wildly ramified at $p$. The tame hypotheses of Theorem
\ref{thm:classical-integral-tests} therefore do not cover the required list.
For modular elliptic curves, the minimal remaining integral-orientation problem
is to prove \eqref{eq:modular-orientation-ratio}, or an equivalent integral
modular-symbol calibration, on those wild rank-zero lists at every precision.
Proposition \ref{prop:modular-rank-zero-tests} then recovers the determinant on
the untwisted coefficient. Under the signed-generator input of Proposition
\ref{prop:untwisted-real-calibration}, the real evaluation of that untwisted
vector is fixed by the same input and is not an additional open comparison.
For a general Artin twist, induction and determinant additivity reduce the
problem to the analogous statements after base change; no general unconditional
comparison is proved here.

\subsection{Multiquadratic signed gluing under an isogeny condition}
\label{subsec:multiquadratic-gluing}

A different class of wild integral tests is available for quadratic twists.
The following conditional proposition isolates the arithmetic content of
\cite[Theorem 2.1]{LiMultiquadratic} in the determinant notation used here.
It concerns signed compact generators and does not assume that the underlying
abelian variety is potentially abelian.

\begin{proposition}[Integral signed gluing for multiquadratic twists]
\label{prop:multiquadratic-signed-gluing}
Assume the signed-generator, comparison, and isogeny-functoriality assertions
of \cite{OpenAILeading}. Let $B/K_0$ be an abelian variety, and let $F_0/K_0$
be Galois with group $D\simeq C_2^s$. Write $X=\operatorname{Hom}(D,\{\pm1\})$,
and let $B^\eta$ be the quadratic twist attached to $\eta\in X$. Let
$H\subseteq X$ be a subgroup of index at most two, and suppose that
\[
 \operatorname{Res}_{K_0/\QQ}B^\eta
 \quad\text{and}\quad
 \operatorname{Res}_{K_0/\QQ}B^{\eta\zeta}
\]
are $\QQ$-isogenous whenever $\eta\in X$ and $\zeta\in H$. Then, at every
prime $p$, the signed compact generators of all $B^\eta$ are the character
specializations of one basis over $\ZZ_p[D]$, uniquely determined and
compatible with Euler-factor transport.
\end{proposition}

\begin{proof}
Evaluate a fixed absolute orientation on the regular coefficient and write
the signed generator at $\eta$ as $b_\eta$ times that reference, with
$b_\eta\in\ZZ_p^\times$. Integral Shapiro transport identifies $b_\eta$ with
the ratio computed for $\operatorname{Res}_{K_0/\QQ}B^\eta$ over $\QQ$.
A $\QQ$-isogeny identifies rational Tate modules, rational Betti and tangent
spaces, point spaces, and the paired dual point spaces. The signed comparison
maps commute with integration, the N\'eron--Tate pairing, Kummer classes, and
the Lie logarithm; hence the two arithmetic generators have the same ratio to
the transported reference. The isogeny hypothesis therefore makes $b_\eta$
constant on each coset of $H$.

If $H=X$, multiplication of the reference basis by the common scalar proves
the assertion. Otherwise let $t\in D$ be the nonidentity element on which
every character in $H$ is trivial, and let $a,b$ be the values of $b_\eta$ on
the two cosets. The element
\begin{equation}\label{eq:multiquadratic-unit}
 u=\frac{a+b}{2}+\frac{a-b}{2}\,t
\end{equation}
lies in $\ZZ_p[D]$, including at $p=2$, because $a$ and $b$ are odd units.
Multiplication by the element obtained by replacing $a,b$ with $a^{-1},b^{-1}$
is the identity, so $u$ is a unit. Its two character values are $a$ and $b$,
and multiplying the reference basis by $u$ gives all prescribed
specializations. Injectivity of character evaluation after scalar extension
proves uniqueness; Euler transport preserves the specializations.
\end{proof}

The construction in \cite[Theorem 3.1]{LiMultiquadratic} supplies examples
satisfying the isogeny hypothesis with arbitrarily large Galois $2$-rank,
using quadratic twists of any fixed non-CM elliptic curve over $\QQ$.
Proposition \ref{prop:multiquadratic-signed-gluing} thus closes a genuine
non-CM signed-gluing scope under the stated external input. It does not cover
the cyclotomic wild lists in Proposition
\ref{prop:modular-rank-zero-tests}, and it does not assert a general phase
formula for nonquadratic Artin representations.

\subsection{Residual gauge after CM tests, geometric realization, and spectral flow}

The rank-zero tests over all potentially abelian sectors determine transfers
to CM fields \cite[\S6]{OpenAIComparisons}, not the entire absolute
orientation.  The following explicit unit, whose form is also used in
\cite[\S9]{OpenAIComparisons}, makes the remaining distinction precise.

\begin{proposition}[A $2$-adic gauge invisible to every CM transfer]
\label{prop:cm-invisible-gauge}
Let $\tilde c\in\Gamma_{\QQ}$ be complex conjugation.  For $a\in\ZZ_2$, the
series $u_a=\exp(4a\tilde c)$ converges in $\ZZ_2[[\Gamma_{\QQ}]]^\times$.
Its determinant ratio is one on every coefficient induced from a CM field.
On a coefficient $Y$ on which $\tilde c$ acts as $-1$, it is
\begin{equation}\label{eq:cm-invisible-gauge}
 d_{u_a}(Y)=\exp(-4a\dim Y).
\end{equation}
In particular, agreement on all CM-transfer tests does not determine the
leading-monomial scaling on wholly odd Artin--Tate coefficients.
\end{proposition}

\begin{proof}
The $2$-adic valuation of $(4a)^n/n!$ tends to infinity, so the exponential
converges.  If $F$ is CM, no conjugate of $\tilde c$ lies in $\Gamma_F$.
The character formula for induced representations \cite[\S7.2]{SerreLGF}
therefore shows that the character of any finite-dimensional representation
induced from $\Gamma_F$ vanishes at $\tilde c$. The determinant--trace identity
\[
 \det\exp(4a\tilde c)=\exp\!\bigl(4a\operatorname{tr}(\tilde c)\bigr)
\]
then shows that the induced ratio is one.  If $\tilde c$ acts as
$-\operatorname{id}$ on $Y$, the trace
is $-\dim Y$, giving \eqref{eq:cm-invisible-gauge}.  For $a\neq0$ this ratio
is different from one.
\end{proof}

This example concerns the leading constants of Artin--Tate coefficients; it
is not a counterexample to Hypothesis \ref{hyp:pure-potentially-abelian} on
non-Artin--Tate Hecke coefficients.  It shows that CM rank-zero prescriptions
alone cannot prove uniqueness of an absolute orientation on every coefficient.

Geometric realization likewise does not choose the missing integral basis.
The realization theorem for Hodge--Tate weights $\{0,1\}$ in
\cite{OpenAIOrigin} identifies an irreducible geometric representation with a
summand of an abelian Tate module.  The coefficient $h^1(A)\otimes\tau$
already belongs to the tensor category generated by such Tate modules, so
this realization supplies no new trivialization of
\eqref{eq:tensor-fundamental-line}.  If $d_u(V)\neq1$, equation
\eqref{eq:tensor-gauge} still gives two different oriented candidates while
the underlying Galois representation is unchanged.

Finally, the spectral-flow construction for a non-CM elliptic curve in
\cite{OpenAISpectralFlow} attaches branch projections $P_j$ to a rational
point and proves the height identity
\[
 \sum_j\|P_j\|^2=2\widehat h_{[0]}(P).
\]
Such identities refine the height pairing already present in $H_{V,a}$.
They do not alter the integral determinant basis.  Periods, heights, and
these branch data can therefore remain fixed while a unit with
$d_u(V)\neq1$ changes the oriented leading candidate.  Neither geometric
origin nor spectral-flow data, without an additional calibrated vector,
proves Hypothesis \ref{hyp:tensor-calibration}.

\subsection{A nonreal phase check}

The following example proves the existence of a nonreal leading phase directly
from CM theory and a theta integral, without using an orientation calibration.
Put $K=\QQ(i)$, $D=1-i$, and consider
\[
 A_D:y^2=x^3+Dx,\qquad P=(i,1).
\]
The endomorphism $J(x,y)=(-x,iy)$ gives its first homology rank one over
$E=\QQ(i)$. Denote this coefficient by $V$, and let $\sigma(i)=i$. If $u^4=D$,
the quartic character $\chi(g)=u/g(u)$ gives $V=h^1(A_1)\otimes\chi$ with
$A_1:y^2=x^3+x$.

\begin{proposition}[A signed nonreal derivative]
\label{prop:cm-nonreal-check}
The function $L_\sigma(V,s)$ has a simple zero at $s=0$, and
\begin{equation}\label{eq:cm-independent-phase}
 L_\sigma'(V,0)\in e^{\pi i/16}\RR_{>0}.
\end{equation}
\end{proposition}

\begin{proof}
Deuring's factorization in the arithmetic-Frobenius convention gives
$L_\sigma(V,s)=L(\bar\psi,1+s)$; see
\cite[Theorem 5.15 and Corollary 5.16]{RubinCM}. The point $P$ is non-torsion.
Indeed, the two good reductions above $5$ used below have orders $8$ and $10$.
Reduction is injective on torsion at these unramified good primes of residue
characteristic $5$ \cite[Chapter VII]{SilvermanAEC}. If $P$ were torsion, its
order would divide $\gcd(8,10)=2$, which is impossible because $y(P)=1\neq0$.
The character form of the Coates--Wiles theorem therefore gives
$L_\sigma(V,0)=0$ \cite[Theorem 10.1]{RubinCM}. Simplicity of the zero will be
proved by the derivative formula below.

Let $f\in\ZZ[i]$ generate the conductor of $\psi$. Only $\varpi=1+i$ can divide
$f$, and $f$ is nonunit because the infinity character sends $-1$ to $-1$. The
finite character on local units has values of exponent four. The $2$-adic
logarithm is an isomorphism on $1+\varpi^3\mathcal O_{K_\varpi}$, and taking
fourth powers corresponds to multiplication by $4$, an element of valuation
$\varpi^4$. Hence these fourth powers fill $1+\varpi^7\mathcal O_{K_\varpi}$,
so $|f|^2\leq2^7$. Put $h=\pi/|f|$, which gives
\begin{equation}\label{eq:cm-exponential-bound}
 e^{-4h}\leq e^{-4\pi/\sqrt{128}}<1/3.
\end{equation}

Write $L_\sigma(V,s)=\sum_{n\geq1}a_nn^{-1-s}$ with the standard
normalization $a_1=1$, and set $\Theta(y)=\sum_{n\geq1}a_ne^{-hny}$. If $\eta$
is the finite unit character,
the Gaussian-lattice form is
\[
 \Theta(y)=\frac14\sum_{z\in\ZZ[i]}\eta(z)\bar z e^{-h|z|^2y}.
\]
For the Fourier kernel $e^{-2\pi i\RE(z\bar\xi)}$, the transform of
$\bar z e^{-h|z|^2y}$ is
\[
 -i\bar\xi(|f|/y)^2e^{-\pi|f||\xi|^2/y}.
\]
Summing over the dual lattice and evaluating the finite character sums gives
$\Theta(y)=Wy^{-2}\overline{\Theta(1/y)}$ with $W=-iG/f$, where $G$ is the
Gauss sum of $\eta$. Mellin integration on $y\geq1$ and the change
$y\mapsto1/y$ on $0<y<1$ therefore give
\begin{equation}\label{eq:cm-completed-theta}
 h^{-1-s}\Gamma(1+s)L_\sigma(V,s)=F(s)+W\overline{F(-\bar s)},
 \qquad F(s)=\int_1^\infty\Theta(y)y^s\,dy.
\end{equation}
Both integrals on the right extend entire functions by exponential decay, and
the identity follows by analytic continuation from the region of absolute
convergence of the Dirichlet series.

Applying the theta transformation twice gives $W\bar W=1$. Moreover
$f\mid(1+i)^7\mid16$, and $\eta$ has values in $\mu_4$ on units, so
$W\in\QQ(\zeta_{16})$. The Gauss-sum expression shows that $W$ and
$\bar W=W^{-1}$ are integral away from $2$. Their product also forces
valuation zero at the unique prime above $2$. Since the cyclotomic Galois
group is abelian, every conjugate of $W$ has modulus one. Lemma
\ref{lem:kronecker} therefore makes $W$ a root of unity in
$\QQ(\zeta_{16})$, necessarily an element of $\mu_{16}$.

Let $\tau_5(\zeta_{16})=\zeta_{16}^5$. Substitution in the Gauss sum gives
\begin{equation}\label{eq:cm-root-fourth-power}
 W^4=\tau_5(W)/W=\overline{\eta(5)}.
\end{equation}
To evaluate $\eta(5)$, direct enumeration of affine points, with the point at
infinity included, gives
\[
 \begin{array}{c|c|c|c|c}
 i\bmod v&D\bmod v&\#A_D(\mathbf F_5)&\Tr F_v&F_v\\ \hline
 2&4&8&-2&-1-2J\\
 -2&3&10&-4&-2-J
 \end{array}
\]
for the two reductions above $5$. In each row the Frobenius endomorphism
satisfies $F_v^2-(\Tr F_v)F_v+5=0$. Factoring this polynomial over $\ZZ[J]$
leaves two possible signs. The differential of $F_v$ is zero, whereas the
differential of $J$ is multiplication by $i\bmod v$; this selects the displayed
factor. These are arithmetic Frobenius elements, and their product in the
coefficient field is
\[
 (-1-2i)(-2-i)=5i.
\]
The Hecke character instead uses geometric Frobenius, so the coefficient before
multiplication by the norm $25$ is $\eta(5)/5=1/(5i)$. Thus $\eta(5)=-i$, and
\eqref{eq:cm-root-fourth-power} gives $W^4=i$.

Put $C_0=F(0)$ and $C_1=F'(0)$. Only norms $n\equiv1\pmod4$ occur. The point
counts and the Weil bound give $|a_5|\leq2\sqrt5$ and $|a_9|=3$, while the
divisor bound on the number of ideals gives $|a_n|\leq2n$. For either $C_0$ or
$C_1$, the $n=1$ term is positive, and the absolute sum of all later terms,
divided by that first term, is at most
\begin{equation}\label{eq:cm-moment-tail}
 \sum_{n>1}\frac{|a_n|}{n}e^{-h(n-1)}.
\end{equation}
For $C_0$ this follows by integrating each exponential term. For $C_1$,
substitute $t=1+n(y-1)$ and use $0\leq\log y\leq\log t$ for $t\geq1$. By
\eqref{eq:cm-exponential-bound}, \eqref{eq:cm-moment-tail} is at most
\[
 \frac{2}{3\sqrt5}+\frac1{27}+2\sum_{k\geq3}3^{-k}
 =\frac{2}{3\sqrt5}+\frac1{27}+\frac19<\frac12 .
\]
Consequently $C_0$ and $C_1$ are nonzero complex numbers of principal argument
in $(-\pi/6,\pi/6)$.

At the central zero, \eqref{eq:cm-completed-theta} gives
$W=-C_0/\overline{C_0}$. Differentiating the same identity and using $L(0)=0$
give
\[
 h^{-1}L_\sigma'(V,0)=C_1-W\overline{C_1}
 =2\RE(C_1/C_0)\,C_0 .
\]
The sector estimates imply $\RE(C_1/C_0)>0$, so the zero is simple and the
derivative has the same argument as $C_0$. Moreover
$L_\sigma'(V,0)/\overline{L_\sigma'(V,0)}=-W$. Taking fourth powers and using
$W^4=i$ yields
\[
 \arg L_\sigma'(V,0)\equiv\pi/16\pmod{\pi/4}.
\]
The only such angle in $(-\pi/6,\pi/6)$ is $\pi/16$, proving
\eqref{eq:cm-independent-phase}.
\end{proof}

This argument determines an individual nonreal ray independently of a period
basis or an integral orientation. It does not assert a compact-cohomology
calibration for the coefficient $V$.

\section{Corollaries and the two remaining problems}\label{sec:conclusion}

\begin{corollary}[Finite algebraic sign algorithm]
Let $E=11\mathrm{a}1$, and let $\chi$ satisfy the hypotheses of Corollary
\ref{cor:parity-determinant}. The following finite procedure determines
$\sigma_\chi$:
\begin{enumerate}
 \item compute $\rho(a/q),\nu(a/q)$ by Theorem
 \ref{thm:manin-reduction}, Table \ref{tab:manin-expansions}, and
 \eqref{eq:11a1-basis-values};
 \item form $R_\chi,I_\chi$, $A_\chi,B_\chi$, and $\mu_\chi$ by exact
 cyclotomic arithmetic;
 \item form $\mathfrak D_\chi$ by \eqref{eq:parity-determinant};
 \item decide the sign of the resulting real algebraic number by real-root
 isolation, or enclose it by directed-rounding interval arithmetic and
 refine until the interval is strictly positive or strictly negative.
\end{enumerate}
Nonvanishing of $\mathfrak D_\chi$ is guaranteed by Corollary
\ref{cor:parity-determinant}, so the refinement procedure terminates.
\end{corollary}

\begin{proof}
Steps (1)--(3) are finite exact operations by Theorem
\ref{thm:manin-reduction}, Theorem \ref{thm:birch}, and the definition of
$\mathfrak D_\chi$. A real algebraic number has an effectively computable
minimal polynomial, and real-root isolation decides its position relative to
zero. Alternatively, inclusion-monotone interval arithmetic gives nested
enclosures whose widths tend to zero. Since $\mathfrak D_\chi\neq0$, some
enclosure eventually lies wholly on one side of zero. Its side is
$\sigma_\chi$ by Corollary \ref{cor:parity-determinant}.
\end{proof}

\begin{remark}[Results closed in their stated scopes]
Theorem \ref{thm:derivative-two-parameter} eliminates every completed Taylor
coefficient and reflection phase, Corollary
\ref{cor:arbitrary-order-algorithm} gives convergent rigorous enclosures, and
Theorem \ref{thm:taylor-recursion} recovers the uncompleted coefficients.
Once exact lower-zero arguments and a nonzero enclosure certify the order,
Theorem \ref{thm:interval-sign} determines the residual sign and modulus.
Corollaries \ref{cor:determinant-modulus} and \ref{cor:parity-modulus} give
exact central-value modulus formulas from finite algebraic determinants.
Corollary \ref{cor:tensor-leading-modulus} gives the general
period--height--algebra modulus formula after calibration, so modulus
determination is not a separate obstruction. Theorem
\ref{thm:no-section} proves nonexistence of a continuous normalization section
in positive torus dimension, while Theorem
\ref{thm:canonical-discontinuous-section} constructs the canonical
shortest-lattice section with lexicographic tie-breaking. No normalization
problem remains for selectors depending only on the modulus vector.
\end{remark}

The preceding results leave exactly the following two general problems.

\begin{openproblem}[Non-potentially-abelian signed tensor calibration]
\label{prob:tensor-calibration}
For a general coefficient $V=h^1(A)\otimes\tau$ that is not potentially
abelian, construct a common $E$-basis $z_V$ and an absolute orientation for
which the compact integral generation statement and
\[
 e_a(z_V)=L_a^*(V,1)\qquad(a:E\hookrightarrow\CC)
\]
both hold. By Theorem \ref{thm:oriented-tensor-presentation}, this single
calibration gives the individual leading coefficients and their arithmetic
phase formula. It also contains the refined integral comparison, rather than
only the unsigned leading modulus.

For untwisted modular elliptic coefficients, Propositions
\ref{prop:modular-rank-zero-tests} and \ref{prop:modular-orientation-ratio}
reduce the concrete integral part to the reduced-norm-one identities on the
wild rank-zero interpolation lists at every precision. Proposition
\ref{prop:untwisted-real-calibration} shows that, under the signed-generator
input, real evaluation of the recovered untwisted vector requires no separate
problem. Proposition \ref{prop:multiquadratic-signed-gluing} closes the
indicated multiquadratic non-CM scope under its isogeny and external-input
hypotheses, but covers neither the cyclotomic wild lists nor general
nonquadratic Artin twists.
\end{openproblem}

\begin{openproblem}[Effective exact arithmetic presentation of higher moments]
\label{prob:effective-higher-moments}
For general $(E,\chi)$ and every $k\geq0$, construct an effective exact
arithmetic presentation of the cuspidal moments $\mu_{E,k}(a/q)$ in the sense
of Definition \ref{def:effective-moment-presentation}, including exact zero
tests for the combinations $Z_{\chi,k}$. Theorem
\ref{thm:effective-moment-order} then gives a terminating determination of the
vanishing order and returns the leading coefficient. This formulation unifies
the arithmetic interpretation of higher moments with exact zero recognition.
It does not impose the stronger and unnecessary requirement that all higher
moments be finite algebraic modular symbols.

At present, Proposition \ref{prop:higher-cuspidal-moments} supplies the exact
moment identities and the analytic recurrence supplies rigorous enclosures.
These enclosures can certify a nonzero coefficient but cannot, by becoming
arbitrarily small, prove that all lower coefficients vanish exactly. The
missing input is therefore the effective exact presentation, not a further
numerical refinement.
\end{openproblem}

\end{document}